%% file: eldred_2.tex
\documentclass[aps,prab,reprint,superscriptaddress,nofootinbib,floatfix]{revtex4-2}
\usepackage{amsmath,amssymb,amsthm,bm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\A}{\mathsf{A}}
\newcommand{\B}{\mathsf{B}}
\newcommand{\C}{\mathsf{C}}
\newcommand{\Heff}{H_{\rm eff}}
\newcommand{\FS}{\|F-s\|^2}
\newcommand{\dqsc}{\Delta Q_{\rm sc}}
\newcommand{\Var}{\mathrm{Var}(F-s)}

\newcommand{\partheading}[2]{\par\needspace{14\baselineskip}\vspace{3ex}\begin{center}\bfseries\large Part #1\\[0.4ex]\normalsize #2\end{center}%
\par\vspace{1ex}\pdfbookmark[0]{Part #1: #2}{part#1}}

\begin{document}

\title{Lie Algebraic Design of Nonlinear Integrable Lattices for Extreme Space-charge}

\author{Jeffrey Eldred}
\date{\today}

\begin{abstract}
Integrator lattices realize the Hamiltonian $H_1+V$ of nonlinear integrable optics with thin kicks separated by
linear phase advances and the negative steps in phase are achieved with phase-advance shy of $2\pi N$. We design integrator
lattices for strong space charge (SC) with Lie-algebraic methods and make preliminary simulations on the University of Maryland Electron
Ring (UMER). SC is modeled as a twist, in which the betatron-averaged SC of each segment commutes with the linear motion, so that a
cell approximates the time-independent form $H_1+V+\kappa W$, with the SC proportional to the total phase required by the integrator. There are
three main theory results alongside the tracking tests. First, \emph{the sign of the step}: with a positive step, SC enhances the potential and limits the core SC tune shift
per cell to $h/2\pi$, the distance to the integer; whereas in a negative step, which only thin kick schemes allow, SC dilutes the potential and a much larger tune space is permitted before encountering the half-integer limit $\tfrac12-|h|/2\pi$.
Second, \emph{deep SC matching}: up to a change of coordinates the SC error at degree three has two
lattice coefficients, a first-order one that vanishes for every fourth-order composition of second-order steps, and
the kick--twist mismatch $\FS$, bounded by $N^2\FS\ge1/48$ for $N$ added turns, which a seven-kick lattice attains. Third, \emph{integrator lattices with a second invariant}: with an axisymmetric kick and a round beam the
lattice is nearly integrable: every element conserves the angular momentum, and the lattice preserves the smooth Hamiltonian
$H_1+V+\kappa W$ up to an SC error of second order in the kick strength. In UMER the positive-step rings, an idealized octupole channel among them, are limited by the integer: with frozen SC their dynamic aperture collapses at a core tune shift of $0.19$ (below which it follows ring periodicity rather than mismatch), and with a field that follows the rms sizes and radial profile of the beam their emittance grows until the core tunes reach the integer. A deep SC-matched ring of 18 thin octupoles with a negative step, which requires the weakest magnets of all cases and has the largest aperture under errors, has no such limit: up to a core tune shift of $0.5$ it keeps a median frozen-SC dynamic aperture of $7$--$8.6\sigma$, and the self-consistent beam stays quiet. These preliminary results indicate a significant increase in space-charge performance under strong nonlinearity for the case of the highly periodic UMER ring, although halo formation and loss mechanisms should be investigated further with particle-in-cell simulation and ultimately in experiment.
\end{abstract}

\maketitle

\section{Introduction}

Danilov and Nagaitsev~\cite{DanilovNagaitsev2010} showed how to build strongly nonlinear focusing lattices whose
motion is regular despite a large amplitude-dependent tune spread. A linear section with phase advance $n\pi$ in
both planes (the ``T-insert'') is followed by a nonlinear channel whose potential scales with the beta function,
so that the normalized Hamiltonian is time independent. In the \emph{integrable} class a special potential admits a
second invariant, as the elliptic potential of the Integrable Optics Test Accelerator
(IOTA)~\cite{Antipov2017}. In the \emph{quasi-integrable} class the potential is an ordinary multipole: the
octupole channel, $V\propto\mathrm{Re}(x+iy)^4$ with strength $\propto\beta^{-3}$, conserves only the Hamiltonian
itself, uses conventional magnets, and was designed for IOTA~\cite{AntipovOctupole2017} and for the University of
Maryland Electron Ring (UMER)~\cite{Ruisard2019}. The simplest second invariant is the angular momentum
$L=xp_y-yp_x$, conserved by axisymmetric forces; it is the basis of round colliding
beams~\cite{DanilovRCB1996} and of the McMillan electron lens~\cite{NagaitsevZolkin2020}.

Baturin~\cite{Baturin2022} recast these constructions as analog symplectic integrators: $H=H_1+V$ is split into a
rotation $H_1=\tfrac12|z|^2$, realized by a phase advance, and thin kicks $V$, and a composition such as
Yoshida's~\cite{Yoshida1990} reproduces the flow of $H$ to high order in the step $h$, with its negative rotation
steps implemented as $2\pi n-|\theta|$.

Nonlinear integrable optics is motivated by high intensity. In simulations with space charge (SC), the tune spread
of an integrable lattice decoheres the envelope oscillations of a mismatched beam and mitigates the halo that the
particle-core resonance drives in a linear lattice~\cite{Webb2012,EldredValishev2018}. Halo drives the uncontrolled
loss that limits the intensity of high-power rings, which motivates integrable optics for a multi-megawatt
rapid-cycling synchrotron~\cite{EldredLebedevValishev2019}; for the IOTA proton program the SC tune shift approaches
$0.5$~\cite{Banerjee2025}.

SC also disturbs these constructions. It changes every phase advance, including the added turns, and it does so by
an amplitude-dependent amount, so the design phases cannot be met for all particles at once. Re-matching the linear
optics for the depressed core, as proposed for integrable rings at high intensity~\cite{EldredLebedevValishev2019},
or matching the beam at injection compensates the SC of the core only, and leaves the low-current particles out of
tolerance~\cite{Romanov2016}; in particle-in-cell simulations of the UMER octupole lattice an SC tune shift of
$0.005$--$0.008$ raised the variation of the invariant from $0.9\%$ to $6.5\%$~\cite{Ruisard2019}.

We treat SC in the \emph{twist model}: the frozen SC force of a fixed beam, averaged over the betatron phase within
each segment, acts as a generator $W$ that commutes with $H_1$; for SC that accrues uniformly with phase, frozen SC is
conjugate to it. In the smooth limit the twists turn $H_1+V$ into $\Heff=H_1+V+\kappa W$, which is time independent.
For any $V$ it is the single invariant of a quasi-integrable system; for an axisymmetric $V(r)$ and a beam that is
round in normalized coordinates, $\Heff$ and $L$ are two invariants in involution, and the smooth system with SC is
integrable. We judge a lattice by how faithfully it reproduces the dynamics of $\Heff$: its frequencies as functions of
the actions, and its tori up to a change of coordinates~\cite{WisdomHolmanTouma1996,BlanesCasasRos1999,
HairerLubichWanner}, using the Lie-algebraic tools of Ref.~\cite{WebbCookEldred2020}. This is the property the halo
mechanism calls for: it acts in the core and bulk of the beam, where the SC is strong, and a distribution that is a
function of the invariants does not change from turn to turn. There are three main results.
\begin{enumerate}
\item \emph{The sign of the step} (Sec.~\ref{sec:sign}). The added turns amplify the SC by the ratio $\Phi/h$ of
total phase to step. With a positive step SC enhances the potential, and the core SC tune shift per cell is limited
to $h/2\pi$, the distance to the integer. A negative step, which only thin kicks allow, makes SC dilute the potential
and moves the limit to the half-integer, seven times farther in the rings of Part~II (Fig.~\ref{fig:sign}), where it is the design choice with the
largest effect.
\item \emph{Deep SC matching} (Secs.~\ref{sec:deg3}--\ref{sec:designs}). Up to a change of coordinates the twist
error at degree three has a first-order coefficient $I$, which vanishes for every fourth-order composition, and a
second-order coefficient, the kick--twist mismatch $\FS$, which obeys $N^2\FS\ge1/48$. Deep SC matching arranges
the kicks and the added turns to make both small at every amplitude, rather than re-matching the linear optics to
the core; the seven-kick lattice T7 attains the bound. Tunes at fixed action in a uniform-$\beta$ model confirm both
coefficients, with departures that grow as $h^2$ and a degree-five first-order term that grows as $h^5$
(Sec.~\ref{sec:numerics}).
\item \emph{Integrator lattices with a second approximate invariant} (Secs.~\ref{sec:shape}--\ref{sec:synth}). The
potential decides which invariants the lattice approximates. With an axisymmetric kick and a round beam every element
conserves the angular momentum $L$, the smooth system with SC is integrable, and the second-order SC error is of
second order in the kick strength, against first order for the octupole. Normal multipoles at different
beta-function ratios realize any axisymmetric $V(r^2)$.
\end{enumerate}
The coefficients rank how closely a lattice follows $\Heff$ in the core and bulk of the beam; the dynamic aperture (DA),
set where the SC is weak, does not follow them (Sec.~\ref{sec:toyda}).

Part~II applies the three results to UMER, a ring of identical FODO cells, with its real optics, frozen SC and errors, and
tests whether a design keeps a stable core and a large DA as the SC grows. The sign of the step gives the clearest
benefit: a deep SC-matched ring with a negative step keeps its DA beyond the integer at which rings with a positive
step, the octupole channel among them, lose theirs. Below that integer, unmatched rings of the same periodicity
recover as much of the advantage as a matched one with a positive step, and clusters of normal octupoles that
approximate the axisymmetric kick keep a smaller DA that does not change with SC or angular momentum. Tracking with a
field that follows the rms sizes and radial profile of the beam agrees with the frozen results and suggests that a
beam pushed past the integer re-equilibrates after a bounded emittance growth. Halo formation, which needs
particle-in-cell simulation, is beyond the scope of this paper.

Part~I comprises Secs.~\ref{sec:model}--\ref{sec:discussion} and Part~II
Secs.~\ref{u:sec:intro}--\ref{u:sec:selfcons}; Sec.~\ref{sec:conclusions} draws the conclusions of both.

\partheading{I}{Theory: the sign of the step, deep space-charge matching and the second invariant}

\section{Model}\label{sec:model}

\subsection{Integrator lattice}
We work in normalized coordinates $z=(x,p_x,y,p_y)$ with equal fractional phase advances in both planes, as the
octupole channel requires~\cite{DanilovNagaitsev2010}. One \emph{cell}, the repeating unit and one step of the
integrator, consists of rotation segments $k=0,\dots,m$ and thin kicks $j=1,\dots,m$ in the order
\begin{equation}
R_0\,K_1\,R_1\,K_2\cdots K_m\,R_m .
\label{eq:cell}
\end{equation}
Kick $j$ applies $p\mapsto p-b_jh\nabla V$, the time-$b_jh$ flow of $V$. Segment $k$ has integrator weight $a_k$
and physical phase advance
\begin{equation}
\phi_k = a_k h + 2\pi n_k > 0,
\label{eq:phases}
\end{equation}
with $\sum_k a_k=\sum_j b_j = 1$. The added turns $n_k\ge0$ leave the linear map unchanged, since $R_{2\pi}=1$, and
realize negative steps $a_kh<0$~\cite{Baturin2022}; since the potentials are even, half turns $R_\pi$ commute with
the kicks and $n_k$ may be half-integer. We consider palindromic schemes of fourth order and take $h>0$ until
Sec.~\ref{sec:sign}. The total phase per cell is $\Phi=h+2\pi N$ with $N=\sum_kn_k$, and the cell tune is
$N+h/2\pi$. A ring of $M$ identical cells advances the smooth system by $Mh$ per turn. Figure~\ref{fig:cell}(a)
shows one cell of the seven-kick lattice T7 of Sec.~\ref{sec:designs}.

\begin{figure*}[t]
\includegraphics[width=0.95\textwidth]{figs/v6/fig_cell.pdf}
\caption{(a) One cell of T7 (Sec.~\ref{sec:designs}), elements in order, not to scale: rotations by
$a_kh+2\pi n_k$ (shaded: an added half turn, which carries almost all of the SC twist at small $h$) and thin kicks
$b_jh$ (bars). (b) Cumulative kick weight $F$ against cumulative excess-twist fraction $s$ (solid) for Yoshida-3,
Suzuki-5, T7 and T7-1, against $F=s$ (dashed); the kick--twist mismatch $\FS$ is the integral of the squared
difference (shaded). Yoshida-3 leaves $[0,1]$; T7 and T7-1 place their interior half turns where $F$ crosses $s$
at the midpoint of the segment.}
\label{fig:cell}
\end{figure*}

\subsection{Nonlinear potentials}
\emph{Octupole channel.} The quasi-integrable potential is
\begin{equation}
V=\tfrac{k}{4}\,\mathrm{Re}(x+iy)^4=k\Big(\tfrac{x^4}{4}+\tfrac{y^4}{4}-\tfrac32x^2y^2\Big).
\label{eq:oct}
\end{equation}
It is harmonic. $H_1+V$ is conserved and, generically, nothing else is; along the diagonals $V=-kr^4/4$, so the
motion is bounded below the saddle energy $1/(4k)$ at $r^2=1/k$.

\emph{Axisymmetric quartic kick.} The integrable potential is
\begin{equation}
V=\tfrac{k}{4}\,r^4=\tfrac k4\big(x^2+y^2\big)^2 .
\label{eq:r4}
\end{equation}
$H_1+V$ conserves $H$ and $L$ and is integrable; for $k>0$ it confines at every energy. It is not harmonic, so no
single magnet produces it (Sec.~\ref{sec:synth}). The two potentials coincide on the axes, in particular in the
invariant plane $y=p_y=0$. Both thin kicks are exact flows, and the $r^4$ kick, being radial, conserves $L$.

\subsection{Space charge as a twist}\label{sec:twist}
\paragraph*{Why a twist.} A frozen beam potential $\varepsilon U(x,y)$ acting along a phase advance $\phi$ gives
the flow of $H_1+\varepsilon U$. To first order in $\varepsilon$ this flow is conjugate, by a near-identity
transformation $e^{X_G}$ with $G=\varepsilon\Psi$ and $\{\Psi,H_1\}=U-W$, to the flow of $H_1+\varepsilon W$, where
$W=\langle U\rangle$ is the average of $U$ over the $H_1$ flow; this is the normal form of a perturbed periodic
flow, and $G$ does not depend on $\phi$. When the SC accrues uniformly with phase, the same $G$ serves every
segment, and the frozen-SC cell is conjugate to a cell in which each segment applies the flow of
$H_1+\varepsilon W$ (Sec.~\ref{sec:discussion} completes the argument). The averaged generator commutes with $H_1$,
$\{H_1,W\}=0$; its flow conserves $H_1$, and we call it a \emph{twist}. Segment $k$ applies the twist for time
$\varepsilon\phi_k$.

\paragraph*{Which average.} With equal fractional tunes the average is over the $H_1$ flow, along which $x$ and $y$
oscillate at the same frequency with a fixed relative phase. Its invariants are $J_x$, $J_y$,
$S_2=xy+p_xp_y$ and $L$, which at fixed $H_1$ lie on the sphere $S_1^2+S_2^2+L^2=H_1^2$ with $S_1=J_x-J_y$. A twist
therefore keeps the dependence on the relative phase, the resonant $2\psi_x-2\psi_y$ (Montague~\cite{Montague1968})
term; averaging $x$ and $y$ independently, as for split tunes, would drop it and is inconsistent with the equal
tunes of the channel.

\paragraph*{Round beams.} If the beam is round in normalized coordinates where the SC accrues (equal emittances
and $\beta_x=\beta_y$), rotations of the $x$--$y$ plane leave $U$ unchanged and rotate the sphere about the $L$
axis, so $W=W(H_1,L)$ and the twist conserves $L$. For a round Gaussian beam of rms size $\sigma$,
\begin{multline}
\tilde W(H_1,L)=-2\sigma^2\Omega_0\!\int_0^1\!\frac{du}{u}\\
\times\Big[1-e^{-u(H_1-\varrho)/2\sigma^2}\hat I_0\big(u\varrho/2\sigma^2\big)\Big],
\label{eq:Wtilde}
\end{multline}
with $\varrho=\sqrt{H_1^2-L^2}$, $\hat I_0(x)=e^{-x}I_0(x)$ and $\Omega_0$ the core detuning rate. Its flow is a
phase advance $W_H=\partial\tilde W/\partial H_1$ in both planes combined with a rotation of the $x$--$y$ plane by
$W_L=\partial\tilde W/\partial L$, which vanishes for flat orbits ($L=0$). A uniform (Kapchinsky--Vladimirsky, KV)
core gives the linear twist $W=-\Omega_0H_1$. The two bracket the cases of interest: the KV twist is the core limit,
with a detuning independent of amplitude, and the Gaussian twist adds the fall-off of the detuning in the tails,
where the nonlinear kicks dominate. Both are used in the tests. A beam that is not round gives a twist that depends
on $S_1$, $S_2$ and $L$ separately; it splits the core tunes, adds the Montague coupling and breaks $L$. Every twist
is even under $z\mapsto-z$.

\paragraph*{Weights.} SC proportional to phase is exact for uniform $\beta$; in a real ring the normalized SC
accrues with path length, and the twist weight of each segment follows its length (Sec.~\ref{sec:inv},
Eq.~\eqref{eq:general}).

\subsection{Lie notation and conventions}\label{sec:conv}
For a phase-space function $F$, let $X_F$ be its Hamiltonian vector field, so $e^{tX_F}$ is the time-$t$ flow and
$[X_F,X_G]=-X_{\{F,G\}}$. Write $\A=X_{H_1}$, $\B=X_V$, $\C=X_W$, with $[\A,\C]=0$ and $e^{2\pi\A}=1$. The cell map
is the palindromic product
\begin{equation}
\mathcal{M}=e^{\phi_m(\A+\varepsilon\C)}e^{b_mh\B}\cdots e^{b_1h\B}e^{\phi_0(\A+\varepsilon\C)} .
\label{eq:map}
\end{equation}
Four expansions meet in Part~I: the \emph{degree} of a Baker--Campbell--Hausdorff (BCH) word is its number of
generators (leading errors have degree three, the next degree five); the \emph{order in SC} is the power of
$\varepsilon$ or $\kappa$; the \emph{order of an integrator} refers to $h$ without SC; and the \emph{order in the
kick strength} is the power of $k$. A ``first-order term of degree five'' is a word with one $\C$ and four $\A$ or
$\B$~\cite{McLachlanBIT1995,LaskarRobutel2001}. Products of maps are written with the first element on the right.
Table~\ref{tab:notation} collects the symbols.

\begin{table}[t]
\caption{Notation.}
\label{tab:notation}
\begin{ruledtabular}
\footnotesize
\begin{tabular}{lp{0.66\columnwidth}}
$z=(x,p_x,y,p_y)$ & normalized coordinates; $r^2=x^2+y^2$\\
$H_1$, $L$ & $\tfrac12|z|^2$; angular momentum $xp_y-yp_x$\\
$V$, $k$ & nonlinear potential; its strength\\
$W$, $\Omega_0$ & twist generator (averaged SC); core detuning rate\\
$h$ & integrator step (time of $H_1+V$ per cell)\\
$a_k$, $n_k$, $\phi_k$ & segment $k$: integrator weight, added turns, phase\\
$b_j$ & weight of kick $j$ ($\sum_k a_k=\sum_jb_j=1$)\\
$N$, $\Phi$ & added turns per cell; total phase $h+2\pi N$\\
$M$ & cells per ring\\
$\varepsilon$, $\kappa$ & SC twist per radian; $\kappa=\varepsilon\Phi/h$\\
$\Heff$ & smooth target $H_1+V+\kappa W$\\
$F$, $s$ & cumulative kick weight; cumulative excess-twist fraction\\
$B_1$, $P_1$, $P_2$ & twist sums, Eq.~\eqref{eq:sums}\\
$I$ & first-order coefficient, Eq.~\eqref{eq:I}\\
$\FS$ & kick--twist mismatch (second-order coefficient)\\
$d_j$, $T_j$ & kick offset; cumulative added turns before kick $j$\\
$h_{\rm eff}$, $k'$ & effective step and strength, Eq.~\eqref{eq:heff}\\
$W_H$, $W_L$ & $\partial W/\partial H_1$, $\partial W/\partial L$\\
$\kappa_\xi$ & chromatic twist strength, Sec.~\ref{sec:chrom}\\
$G_2$, $\mathcal C$ & generator of Prop.~\ref{prop:axi}; SC coherence\\
$\delta\nu$ & tune error at fixed action\\
$\dqsc$, $T$ & core SC tune shift and octupole time $Mh$ of a ring\\
$\A,\B,\C$ & Lie operators of $H_1$, $V$, $W$\\
\end{tabular}
\end{ruledtabular}
\end{table}

\section{Factorization and the smooth target}\label{sec:fact}

Because $\A$ and $\C$ commute and $e^{2\pi n\A}=1$, each segment factorizes as
\begin{equation}
e^{\phi_k(\A+\varepsilon\C)} = e^{a_kh(\A+\varepsilon\C)}\; e^{2\pi\varepsilon n_k\C}.
\label{eq:factor}
\end{equation}
A half turn $e^{\pi\A}$ commutes with $\B$ and $\C$ and can be collected at the end of the cell, where an odd number
of them is the inversion $z\mapsto-z$, a symmetry of every element. The cell map is therefore the integrator applied
to $\A+\varepsilon\C$ and $\B$, which composes the SC $\varepsilon h$ of the fractional segments to full order, with
an \emph{excess twist} $e^{2\pi\varepsilon n_k\C}$ inserted in each segment that carries added turns. At first
degree,
\begin{gather}
\log\mathcal{M} = h(\A+\B)+\varepsilon\Phi\,\C+\dots,\nonumber\\
\Heff = H_1 + V + \kappa W,\qquad \kappa=\frac{\varepsilon\Phi}{h} .
\label{eq:Heff}
\end{gather}
The SC per radian is amplified by $\Phi/h$, $64$ for two added turns at $h=0.2$, because the nonlinear potential
acts only for the integrator time. The product $\kappa h=\varepsilon\Phi$ is the SC phase shift of the core per cell
in units of $\Omega_0$. We compare lattices at equal $\kappa$ and $h$, i.e., at equal SC per cell and the same
target; Sec.~\ref{sec:fixedeps} compares them instead at equal SC per radian, the physical comparison for uniform
$\beta$. In a real ring the SC weights follow the segment lengths, and $I$ and $\FS$ must be evaluated with them
(Eq.~\eqref{eq:general}).

\paragraph*{The integer limit.} Neither potential has a quadratic term, so near the core $\Heff\simeq(1-\kappa\Omega)
H_1$ for a round beam: the effective step $h(1-\kappa\Omega)$ shrinks as SC rises and the effective strength
$k/(1-\kappa\Omega)$ diverges as $\kappa\Omega\to1$, where the cell becomes a pure kick at an integer cell tune. The
depressed core tune must not reach the integer set by the added turns:
\begin{equation}
\kappa\Omega_{\max} < 1,\qquad \Delta Q_{\rm sc}^{\rm (cell)}=\frac{\kappa\Omega_{\max} h}{2\pi}<\frac{h}{2\pi}.
\label{eq:stab}
\end{equation}

\paragraph*{Quasi-integrability: the single invariant.} $\Heff$ is time independent for every twist and every $V$,
so the smooth SC system conserves it. For a round KV core, $\Heff=(1-\kappa\Omega_0)[H_1+V/(1-\kappa\Omega_0)]$ is
the original channel with strength $k'=k/(1-\kappa\Omega_0)$~\cite{DanilovNagaitsev2010}. For a Gaussian beam and
the octupole, $\Heff$ combines a core detuning with the octupole detuning: SC shifts the invariant but does not
remove it.

\paragraph*{Integrability: the second invariant $L$.} For a round beam, $\{L,H_1\}=\{L,W\}=0$, so an axisymmetric
$V(r)$ gives a smooth system with two invariants in involution, $\Heff$ and $L$: it is integrable with SC, as
$H_1+V$ is without. Within the separable classes of Danilov and Nagaitsev this singles out the polar class with
$g(\theta)=0$: for $V=f(r)+g(\theta)/r^2$ a nonlinear round SC conserves $L^2+2g$ only if $g'=0$, and the elliptic
potential's invariant is not conserved by $\Heff$ with a nonlinear $W$. The separability needed here is in
normalized coordinates, where Laplace's equation constrains each magnet but not their sum (Sec.~\ref{sec:synth}).

\section{The sign of the step}\label{sec:sign}
A thin-kick lattice may also run its integrator backwards, $h<0$, with the added turns in the segments where
$a_k>0$ and a cell tune just below an integer or half-integer. Since $\varepsilon>0$, $\kappa<0$, and for the round
KV core
\begin{equation}
\Heff=(1+|\kappa|\Omega_0)\Big[H_1+\frac{V}{1+|\kappa|\Omega_0}\Big]:
\end{equation}
SC \emph{dilutes} the potential, $k'=k/(1+|\kappa|\Omega_0)$, where for $h>0$ it enhances it. In both cases the cell
approximates the time-$h_{\rm eff}$ flow of $H_1+k'V$ with
\begin{equation}
h_{\rm eff}=h(1-\kappa\Omega_0)=h-\varepsilon\Phi\Omega_0 ,
\label{eq:heff}
\end{equation}
which shrinks to zero for $h>0$ and grows in magnitude for $h<0$ (for a Gaussian beam with the local rate in place
of $\Omega_0$). Since $h_{\rm eff}k'=hk$, the kick per cell is the same for both signs; only its ratio to the
rotation changes. For $h<0$ the limit comes from the cell itself: when $|h_{\rm eff}|$ reaches $\pi$ the cell tune is
a half-integer and the cell approximates no short flow. The \emph{half-integer limit} is
\begin{equation}
\Delta Q_{\rm sc}^{\rm (cell)}=\frac{\varepsilon\Phi\Omega_{\max}}{2\pi}<\frac12-\frac{|h|}{2\pi}\qquad(h<0),
\label{eq:stabneg}
\end{equation}
against $h/2\pi$ for $h>0$. Before it, the cell crosses resonances that the potential drives: a quartic $V$ has
harmonics $m=4$ along the orbits of $H_1$, so at first order in $k$ the cell resonates at $|h_{\rm eff}|=\pi/2$, a
cell tune of $\tfrac14$, reached at $\Delta Q_{\rm sc}^{\rm (cell)}=\tfrac14-|h|/2\pi$; higher orders in $k$ add
narrower resonances at $\tfrac16$, $\tfrac13$, $\tfrac18$ and $\tfrac38$. At $|h|=0.4$ these reaches are $0.19$
and $0.44$ per cell, against $0.06$ for $h>0$. A continuous channel, whose phase advance is its integrator time,
always has $h>0$. The sign also reverses the relation between polarity and target: with $h<0$ a polarity that raises
the tune with amplitude realizes $H_1-V$, which for the octupole is the same channel rotated by $45^\circ$ and for
$r^4$ a non-confining potential.

Figure~\ref{fig:sign} shows both signs for three cells per turn with $|h|/2\pi=0.063$, as in the UMER rings of
Part~II, at a core tune shift of $0.15$ per turn. The SC tune shift of an orbit falls as $4/a^2$ outside the core,
to a fifth of the core value at $4\sigma$, so SC moves the core along the tune line while the tails stay near the
bare tune. With $h>0$ the core sits $0.013$ per cell above the integer, which it reaches at $\dqsc=0.19$, and
$|k'/k|=|h/h_{\rm eff}|$ rises to $4.8$ in the core and diverges at the bound. With $h<0$ the same shift moves the core
away from the integer and dilutes the potential to $0.56$ of its vacuum strength; the next limits are the quarter and
the half-integer, at $\dqsc=0.56$ and $1.31$.

The formulas of Secs.~\ref{sec:deg3}--\ref{sec:comp} hold for either sign, but a negative step needs its own layout of
added turns, and with it $I$ and $\FS$ change: with half turns in the segments with $a_k>0$, Yoshida-3 has $N=1$ and
$\FS=1/12$, Suzuki-5 $N=2$ and $\FS=0.0138$, and T7 needs $N=3$ and has $I=0.018$. T7Ux3 of Part~II is a lattice
designed for $h<0$. Section~\ref{sec:negnum} tests both signs in tracking, Eq.~\eqref{eq:epsmaxneg} compares their
reach at fixed SC per radian, and Part~II compares them in a real ring.

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/eldred2/fig_sign.pdf}
\caption{The sign of the step in a model of three identical steps per turn with $|h|/2\pi=0.063$, as in T7U+x3
($h>0$, $Q=6.19$) and T7Ux3 ($h<0$, $Q=5.81$) of Part~II, at $\dqsc=0.15$. Planar orbits in a round Gaussian beam
have the SC tune shift $\dqsc[1-e^{-\alpha}I_0(\alpha)]/\alpha$, $\alpha=a^2/4$; the octupole adds a detuning of
$0.02$ per step at $7.5\sigma$, raising the tune of orbits on the axes (solid) and lowering it on the diagonals
(dashed); there are no lattice harmonics and no coherent response. (a) Per-step tune minus the integer against
amplitude (right axis: ring tune). Dots: the core; open circles: tune extrema; shaded: amplitude distribution of the
beam. (b) Strength of the potential relative to the rotation, $|k'/k|=|h/h_{\rm eff}(a)|$, without the octupole
detuning.}
\label{fig:sign}
\end{figure*}

\section{Degree-three words}\label{sec:deg3}

\begin{lemma}[pure compositions]\label{lem:pure}
Let a symmetric composition have $\A$-weights $v_k$ and $\B$-weights $\beta_j$, and let $t_j(v)=\sum_{k<j}v_k$.
Define
\begin{align}
D_1(u,v)&=\tfrac12\big[\textstyle\sum_j\beta_j t_j(u)t_j(v)-\tfrac13\bar\beta\,\bar u\,\bar v\big],\nonumber\\
D_2(v)&=\tfrac12\big[\textstyle\sum_{i<j}\beta_i\beta_j\,(t_j(v)-t_i(v))-\tfrac16\bar\beta^2\bar v\big],
\end{align}
where a bar denotes the sum of a weight vector. Then the degree-3 part of $\log\mathcal{M}-\bar v\A-\bar\beta\B$ is
$D_1(v,v)[\A,[\A,\B]]-D_2(v)[\B,[\B,\A]]$.
\end{lemma}
\noindent\textit{Proof sketch.} In the interaction picture,
$\mathcal{M}=e^{\bar v\A}\prod^{\leftarrow}_j e^{\beta_j\B(t_j)}$ with $\B(t)=e^{-t\A}\B e^{t\A}$; comparing the first
two Magnus terms with those of the exact flow gives the two quadrature errors. \qed

\begin{proposition}[twist words]\label{prop:deg3}
For the cell map~\eqref{eq:map} with palindromic $a,b,n$, set $\alpha=ah$ and $\gamma=\varepsilon\phi$. The degree-3
part of $\log\mathcal{M}-h(\A+\B)-\varepsilon\Phi\C$ is
\begin{multline}
D_1(\alpha,\alpha)[\A,[\A,\B]]-D_2(\alpha)[\B,[\B,\A]]\\
+2D_1(\alpha,\gamma)[\C,[\A,\B]]-D_2(\gamma)[\B,[\B,\C]]\\
+D_1(\gamma,\gamma)[\C,[\C,\B]] .
\label{eq:deg3}
\end{multline}
\end{proposition}
\noindent\textit{Proof.} Modulo $[\A,\C]=0$ and the Jacobi identity, the degree-3 subspace is spanned by these five
words. The substitution $\C\mapsto\omega\A$ is a Lie-algebra homomorphism for every scalar $\omega$; it maps
$\mathcal{M}$ onto the pure composition with $\A$-weights $\alpha+\omega\gamma$, and Lemma~\ref{lem:pure}, matched
power by power in $\omega$, gives Eq.~\eqref{eq:deg3}. \qed

\smallskip
Let $\tau_j$ and $T_j$ be the cumulative $a$ and $n$ before kick $j$, and $F_k=\sum_{j\le k}b_j$. For a fourth-order
scheme the twist coefficients of Eq.~\eqref{eq:deg3} are
\begin{gather}
q_1 = 2\pi\varepsilon h^2B_1,\qquad q_2 = -\pi\varepsilon h^2P_2,\nonumber\\
q_3 = \tfrac12 h(2\pi\varepsilon)^2P_1 + 2\pi\varepsilon^2h^2B_1,
\label{eq:qs}
\end{gather}
with the \emph{twist sums}
\begin{align}
B_1 &= \textstyle\sum_j b_j(\tau_j-\tfrac12)(T_j-\tfrac N2)-\tfrac{N}{12},\nonumber\\
P_2 &= \textstyle\sum_{i<j} b_ib_j\,(T_j-T_i)-\tfrac N6,\nonumber\\
P_1 &= \textstyle\sum_j b_j(T_j-\tfrac N2)^2-\tfrac{N^2}{12}.
\label{eq:sums}
\end{align}
The map is then the time-$h$ flow of
\begin{multline}
\tilde H=\Heff+2\pi\varepsilon h B_1\{W,\{H_1,V\}\}-\pi\varepsilon h P_2\{V,\{V,W\}\}\\
+2\pi\varepsilon^2\big(\pi P_1+hB_1\big)\{W,\{W,V\}\}+O(h^4,\varepsilon^3).
\label{eq:Htilde}
\end{multline}
A matrix test with $10\times10$ matrices obeying $[\A,\C]=0$, $e^{2\pi\A}=1$ and a random even $\B$, at $h=0.02$ and
$\varepsilon=0.002$, reproduces Eq.~\eqref{eq:qs} to $2\times10^{-3}$ relative for all lattices of
Sec.~\ref{sec:designs}.

The twist sums are tied to the cumulative distributions of kicks and twists. Let $s\in[0,1]$ be the cumulative twist
fraction, segment $k$ occupying an interval of length $\ell_k=n_k/N$, and $F(s)$ the cumulative kick weight, a step
function with $F=F_k$ on segment $k$ [Fig.~\ref{fig:cell}(b)].

\begin{lemma}[$L^2$ identity]\label{lem:L2}
For any symmetric scheme with $n_k\ge0$ and kick weights of either sign,
\begin{equation}
\frac{P_2}{N}=\frac{P_1}{N^2}-\FS,\qquad \FS=\int_0^1\big(F(s)-s\big)^2ds .
\label{eq:L2}
\end{equation}
\end{lemma}
\noindent The proof is in Appendix~\ref{app:proofs}.

\section{Changes of coordinates and the invariant twist error}\label{sec:inv}

A near-identity canonical transformation $e^{X_G}$, for example a move of the observation point along the cell,
replaces $\tilde H$ by $\tilde H+\{\tilde H,G\}+O(G^2)$. Such a term moves the invariant tori in the coordinates of
the observation point but leaves the dynamics on them unchanged: frequencies, resonances, dynamic aperture and
diffusion. Only the part of $\tilde H-\Heff$ that is not of the form $\{\Heff,G\}$ matters, the principle of
processed integrators~\cite{WisdomHolmanTouma1996,BlanesCasasRos1999}.

\begin{proposition}[invariant twist error]\label{prop:inv}
Modulo terms $\{\Heff,G\}$, the twist part of Eq.~\eqref{eq:Htilde} is
\begin{multline}
\tilde H-\Heff\equiv\pi\varepsilon h\,I\,\{V,\{V,W\}\}\\
+2\pi^2\varepsilon^2\big(N^2\FS-N\,I\big)\{W,\{W,V\}\},
\label{eq:inv}
\end{multline}
with the first-order coefficient
\begin{equation}
I=2B_1-P_2 .
\label{eq:I}
\end{equation}
\end{proposition}
\noindent\textit{Proof.} Take $G=g\{W,V\}$. Because $\{H_1,W\}=0$,
$\{\Heff,\{W,V\}\}=\{W,\{H_1,V\}\}-\{V,\{V,W\}\}+\kappa\{W,\{W,V\}\}$. Choosing $g=-2\pi\varepsilon hB_1$ removes
the first word of Eq.~\eqref{eq:Htilde}; the coefficient of $\{V,\{V,W\}\}$ becomes $\pi\varepsilon h(2B_1-P_2)$,
and that of $\{W,\{W,V\}\}$ becomes $2\pi^2\varepsilon^2(P_1-2NB_1)$, using $\kappa h=\varepsilon(h+2\pi N)$.
Lemma~\ref{lem:L2} gives $P_1-2NB_1=N^2\FS-NI$. No other generator at this degree is available for general $V$:
$G\propto\{H_1,V\}$ adds pure words, which vanish for a fourth-order scheme. \qed

\paragraph*{A single first-order condition.} A lattice is \emph{twist-compensated}, free of first-order error at this
degree for every twist, if and only if
\begin{equation}
I=0 .
\label{eq:criterion}
\end{equation}
The word $\{V,\{V,W\}\}$ has a nonzero average along the orbits of $\Heff$, so $I\neq0$ shifts the frequencies at
first order. First-order terms of degree five, $O(\varepsilon h^3)$ in $\tilde H$, are not controlled by $I$; their
ratio to the second-order term scales as $h^2/(\kappa\Phi\FS)$, so the better a lattice is matched, the more they
matter.

\paragraph*{The kick--twist mismatch.} With $I=0$ and $\varepsilon=\kappa h/\Phi$,
\begin{equation}
\tilde H-\Heff\equiv\tfrac12\kappa^2h^2\Big(\frac{2\pi N}{\Phi}\Big)^2\FS\;\{W,\{W,V\}\}.
\label{eq:second}
\end{equation}
At equal SC per cell and $2\pi N\gg h$ the lattices are ranked by $\FS$ alone, the \emph{kick--twist mismatch}; at
fixed SC per radian by $N^2\FS$ (Sec.~\ref{sec:fixedeps}). Neither depends on $V$. The bracket is the second
derivative of $V$ along the twist flow: it measures how strongly the twist bends the shape of $V$, and it vanishes
in the tails, where the SC rates fall to zero.

\paragraph*{No fourth-order scheme removes the second-order error.} $F$ is a step function and $s$ is continuous,
so $\FS>0$ whenever all $n_k\ge0$; otherwise $(n/N,b)$ would be a splitting of order $\ge3$ with non-negative
coefficients for one operator~\cite{Sheng1989,Suzuki1990,GoldmanKaper1996,BlanesCasas2005}. Each interior twist
segment can at best sit where $F$ equals the midpoint of its own interval, while the end segments have $F=0$ and $1$
fixed, which gives the granularity bound (Appendix~\ref{app:proofs})
\begin{equation}
\FS\ge\tfrac1{12}\sum_{0<k<m}\ell_k^3+\tfrac13\big(\ell_0^3+\ell_m^3\big).
\label{eq:granular}
\end{equation}
With half turns as the unit, every twist segment has $\ell_k\ge1/(2N)$, and the bound is smallest when all $2N$ half
turns sit in separate interior segments:
\begin{equation}
N^2\FS\ge\tfrac1{48}
\label{eq:absbound}
\end{equation}
for every lattice. We call a twist-compensated lattice \emph{deep SC-matched} when its mismatch attains the
bound~\eqref{eq:granular} for its layout. The lattice can only lower the coefficient of $\{W,\{W,V\}\}$; the bracket
belongs to $V$ and $W$.

\paragraph*{The removable part.} The generator $G=-2\pi\varepsilon hB_1\{W,V\}$ displaces the tori at the
observation point relative to those of $\Heff$, so $\Heff$ evaluated there oscillates along an orbit. $B_1$ and $P_2$
change with the observation point, $I$ and $\FS$ do not. The displacement matters only if $\Heff$ is to be measured
at a given location; it does not degrade the beam.

\paragraph*{Independence of the beam.} Neither $I$ nor $\FS$ depends on $W$. The criterion~\eqref{eq:criterion}
holds for every beam distribution, round or not, and at every amplitude. Setting $\C=-\Omega_0\A$ shows that at degree
three, compensation of a uniform fractional change of all phases (linear SC or chromaticity, Sec.~\ref{sec:chrom})
implies compensation of any twist.

\paragraph*{General twist weights.} In a real ring the twist $w_k$ of segment $k$ follows its length and is neither
proportional to $\phi_k$ nor palindromic. Treating the whole twist per cell, $\theta=\sum_kw_k$, as excess twist with
fractions $\hat w_k=w_k/\theta$, and with $\Heff=H_1+V+(\theta/h)W$,
\begin{multline}
\tilde H-\Heff\equiv\tfrac12\theta h\,I(\hat w)\,\{V,\{V,W\}\}\\
+\tfrac12\theta^2\big[\mathrm{Var}(F-s)-I(\hat w)\big]\{W,\{W,V\}\},
\label{eq:general}
\end{multline}
with $s$ the cumulative $\hat w$ and $\mathrm{Var}(F-s)=\FS-\big(\int_0^1(F-s)\,ds\big)^2$; the mean is a shift of the
observation point and vanishes for palindromic weights. For weights proportional to the phases it reduces to
Eq.~\eqref{eq:inv}. The matrix test confirms it with random non-palindromic weights to $1\%$; without the subtraction
of the mean, $\FS$ misses the second-order coefficient by up to a factor of two.

\section{First order: kick offsets and compositions}\label{sec:comp}

Write any symmetric scheme as a composition with kick offsets: kick $j$ sits at rotation
$\tau_j=\tfrac12(F_{j-1}+F_j)+d_j$, where $\tfrac12(F_{j-1}+F_j)$ is the center of its rotation window in a
composition of second-order steps $e^{\frac{c}{2}h\A}e^{ch\B}e^{\frac{c}{2}h\A}$ with $c_j=b_j$.

\begin{proposition}[kick offsets]\label{prop:offsets}
For every symmetric fourth-order scheme and every $n\ge0$,
\begin{equation}
I=2\sum_jb_jd_j\big(T_j-\tfrac N2\big).
\label{eq:Ioffsets}
\end{equation}
\end{proposition}
\noindent The proof (Appendix~\ref{app:proofs}) is a summation by parts.

\begin{corollary}\label{cor:comp}
Every fourth-order composition of second-order steps ($d_j=0$), with its added turns in rotation segments, has $I=0$
for every placement of the turns, palindromic or not, and for continuous twist weights. In particular the
Yoshida~\cite{Yoshida1990} and Suzuki~\cite{Suzuki1990} lattices, and Baturin's fourth-order
lattice~\cite{Baturin2022}, are twist-compensated.
\end{corollary}

The reason is the transport of an excess twist (Lemma~\ref{lem:transport}). At the boundaries between second-order
steps the partial product of a composition is the smooth flow up to $O(h^3)$; a twist inserted there is carried to
the end of the cell by the smooth flow, and its first-order effect is a total second time derivative along the
smooth orbit, whose average vanishes. A twist placed \emph{inside} a second-order step gives kick offsets
$d_j\neq0$ and in general $I\neq0$.

\paragraph*{Second-order lattices and the continuous channel.} For a scheme of second order the pure words survive,
with coefficient $p_1=D_1(\alpha,\alpha)/h$ of $\{H_1,\{H_1,V\}\}$. Removing this word leaves the twist word
$-\kappa p_1\{W,\{H_1,V\}\}$, and with $t_1$, $t_2$, $t_3$ the coefficients of $\{W,\{H_1,V\}\}$, $\{V,\{V,W\}\}$
and $\{W,\{W,V\}\}$ in $\tilde H$ the invariant coefficients become
\begin{equation}
t_1+t_2-\kappa p_1\quad\text{and}\quad t_3-\kappa t_1+\kappa^2p_1 ,
\label{eq:inv2}
\end{equation}
which reduce to those of Eq.~\eqref{eq:inv} for $p_1=0$.
\begin{itemize}
\item \emph{One kick per cell}, the classic ring with a single thin nonlinear element, has $p_1=-h^2/24$ and the
invariant SC error $(\kappa h^2/24)\{V,\{V,W\}\}$: purely first order, the change of the lattice's own $O(h^2)$ error
when SC depresses the rotation.
\item \emph{$m$ equal second-order steps} with the added turns at the cell ends have the first-order error
$(\kappa h^2/24m^2)\{V,\{V,W\}\}$.
\item \emph{The continuous channel} with a T-insert of $N$ turns is the limit $m\to\infty$. Its partial maps are
exact flows, so its first-order error vanishes at every degree; its twists sit at $F=0$ and $1$, so $\FS=1/12$.
\end{itemize}
The first-order error thus has two sources, excess twists inside second-order steps and the lattice's own integrator
error; fourth order removes the second at degree three and compositions remove the first. At degree five,
first-order terms $O(\varepsilon h^3)$ remain for every lattice except the exact channel and grow with the step
lengths: Yoshida-3, with a largest coefficient of $1.70$, has a degree-five first-order remainder $31$ times that of
Suzuki-5 (Sec.~\ref{sec:numerics}).

\section{Second order: the mismatch and the lattice T7}\label{sec:designs}

At equal SC per cell the error of a lattice with $I=0$ has three parts at leading order: the pure integrator error,
of order $h^4$; the second-order twist error~\eqref{eq:second}; and the first-order twist terms of degree five,
which $I$ does not control. Table~\ref{tab:designs} and Fig.~\ref{fig:cell}(b) compare the lattices.

\emph{Yoshida-3} has steps $\gamma_1=1/(2-2^{1/3})\approx1.351$ and $\gamma_2\approx-1.702$; its negative central
step forces the added turns into the two segments around the central kick, where $F$ is furthest from $s$, and
$\FS=1.23$. \emph{Suzuki-5}~\cite{Suzuki1990} keeps its steps below $0.66$, which gives the smallest pure error, but
still places both twists in reverse order, $F=0.83$ before $0.17$, with $\FS=0.356$; no five-stage composition does
much better.

\emph{T7.} A seven-kick symmetric lattice has six parameters, of which the fourth-order conditions and $I=0$ fix
three. We minimized $\FS$ for each palindromic vector of half turns with $N\le3$, subject to fourth order, $I=0$,
coefficients bounded by unity and $a_k\ge0.02$ in segments without added turns, and within $0.1\%$ of the minimum a
random-matrix proxy of the pure error. T7 (Appendix~\ref{app:coeffs}) is the result for $N=2$: two of its four half
turns sit at the cell ends and two inside, at the midpoints of their twist intervals, so it attains the bound for
this layout, $\FS=5/384=0.0130$, ninety-five times below Yoshida-3. It has kick offsets, so its $I=0$ holds for the
weights it was designed for: a redistribution of the twist by length can undo it, and random changes of the weights
by $\pm30\%$ give the $I_{30}$ of Table~\ref{tab:designs}. A lattice for a real ring must have $I=0$ imposed with its
actual weights. Lattices with all half turns interior reach the absolute bound~\eqref{eq:absbound}: T7-1, with seven
kicks and one added turn ($\FS=1/48$), and T9-2, with nine kicks and two ($\FS=1/192$), from the same search.

\begin{table*}[t]
\caption{Lattices studied ($h>0$). $N$: added turns per cell; $I_{30}$: rms of $I$ when each segment's twist weight is
multiplied by an independent factor uniform in $[0.7,1.3]$ ($h=0.2$, 2000 draws); $\FS$: kick--twist mismatch, with
the granularity bound~\eqref{eq:granular}; $N^2\FS$: the mismatch at fixed SC per radian; $\delta\nu_0$: pure
integrator tune error per cell at fixed action, octupole $k=0.5$, $h=0.2$, $3\sigma$; max: largest $|a_k|$,
$|b_j|$; $\delta\nu_\varepsilon$: total tune error per cell at fixed SC per radian
($\varepsilon\Omega_0=2.33\times10^{-3}$, $\kappa\Omega_0=0.1$, Gaussian SC) at $1\sigma$ and $3\sigma$
(Sec.~\ref{sec:fixedeps}).}
\label{tab:designs}
\begin{ruledtabular}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{lrrrrrrrrr}
lattice & kicks & $N$ & $I_{30}$ & $\FS$ & bound & $N^2\FS$ & $\delta\nu_0$ & max & $\delta\nu_\varepsilon$ ($1\sigma$/$3\sigma$)\\
\hline
Yoshida-3 & 3 & 2 & 0 & 1.234 & 0.021 & 4.93 & $-6.6\times10^{-8}$ & 1.70 & $4.9\times10^{-9}$ / $5.6\times10^{-7}$\\
Suzuki-5 & 5 & 2 & 0 & 0.356 & 0.021 & 1.42 & $-9.2\times10^{-10}$ & 0.66 & $8.1\times10^{-10}$ / $6.1\times10^{-9}$\\
T7 & 7 & 2 & $5\times10^{-5}$ & 0.0130 & 0.0130 & 0.052 & $1.6\times10^{-9}$ & 0.94 & $2.1\times10^{-10}$ / $1.2\times10^{-8}$\\
T7-1 & 7 & 1 & $1.0\times10^{-4}$ & 0.0208 & 0.0208 & 0.021 & $1.3\times10^{-9}$ & 0.58 & $1.2\times10^{-11}$ / $3.3\times10^{-10}$\\
T9-2 & 9 & 2 & $1.2\times10^{-3}$ & 0.0052 & 0.0052 & 0.021 & $2.1\times10^{-9}$ & 0.93 & $2.4\times10^{-10}$ / $1.6\times10^{-8}$\\
\end{tabular}
\end{ruledtabular}
\end{table*}

\section{The potential: the shape of $V$ and the second invariant}\label{sec:shape}

The lattice sets the coefficient of $\{W,\{W,V\}\}$ and cannot make it vanish; the bracket depends only on $V$ and
$W$. Here we ask which part of it survives a change of coordinates. The potential cannot remove the second-order
error, but it decides which invariants the lattice approximates and the order of the error in the kick strength.

\paragraph*{Only the betatron average matters.} Write $V=\langle V\rangle+\tilde V$, with $\langle\cdot\rangle$ the
average over the $H_1$ flow. Since $\tilde V=\{H_1,\chi\}$ and $\{H_1,W\}=0$, $\{W,\{W,\tilde V\}\}$ is a change of
coordinates up to higher order in the twist. What remains is $\{W,\{W,\langle V\rangle\}\}$, a function on the
sphere of fixed $H_1$.

\paragraph*{Round beams: the angular order.} For a round beam the twist rotates the $x$--$y$ plane at the rate
$W_L$, constant along each orbit, and a potential of angular order $\ell$ acquires the phase $\ell\theta$ under a
rotation by $\theta$. Hence
\begin{equation}
\big\langle\{W,\{W,V_\ell\}\}\big\rangle=-\ell^2\,W_L^2\,\langle V_\ell\rangle .
\label{eq:ell2}
\end{equation}
For the octupole, $\ell=4$, and the second-order error~\eqref{eq:second} acts as an orbit-dependent reduction of the
octupole strength,
\begin{equation}
k_{\rm eff}=k\Big[1-8\kappa^2h^2\Big(\frac{2\pi N}{\Phi}\Big)^2\FS\,W_L^2\Big],
\label{eq:keff}
\end{equation}
which distorts the slow dynamics on the sphere and is of first order in $k$. It vanishes for flat orbits ($L=0$), for
a round KV beam ($W_L=0$) and in the tails. A two-dimensional vacuum potential is a sum of harmonics with $\ell\ge3$
($\ell\ge4$ with half turns), so no single vacuum magnet makes Eq.~\eqref{eq:ell2} vanish; the octupole has the
smallest $\ell^2$ among those with half turns. Only $\ell=0$, an axisymmetric $V$, does.

\begin{proposition}[axisymmetric kicks]\label{prop:axi}
Let $V=V(r)$ and $W=W(H_1,L)$. Then:
\begin{enumerate}
\item[(i)] Every element of the cell conserves $L$, and so does the cell map, at every order in $h$, $\varepsilon$ and
$k$; at fixed $L$ the map is a symplectic map of one degree of freedom in $(r,p_r)$.
\item[(ii)] The smooth system $\Heff=H_1+V+\kappa W$ is integrable, with invariants $\Heff$ and $L$.
\item[(iii)] Exactly,
\begin{gather}
\{W,\{W,V\}\}=\{H_1+\kappa W,\,G_2\},\nonumber\\
G_2=\frac{W_H^2}{1+\kappa W_H}\{H_1,V\},
\label{eq:G2}
\end{gather}
so that, modulo $\{\Heff,\cdot\}$, $\{W,\{W,V\}\}\equiv-\{V,G_2\}$, which is of second order in $V$.
\end{enumerate}
\end{proposition}
\noindent\textit{Proof.} (i) The kick is radial, the rotation conserves $L$, and the round twist is a rotation by
$W_H$ in both planes and of the $x$--$y$ plane by $W_L$. (ii) $\{L,H_1\}=\{L,V\}=\{L,W\}=0$. (iii) Since $W$, $W_H$
and $W_L$ depend only on $H_1$ and $L$, and $\{L,V\}=0$, $\{W,\{W,V\}\}=W_H^2\{H_1,\{H_1,V\}\}$, and
$\{H_1+\kappa W,f\{H_1,V\}\}=f(1+\kappa W_H)\{H_1,\{H_1,V\}\}$ for any $f(H_1,L)$. \qed

\smallskip
The denominator $1+\kappa W_H$ is the depressed tune of the target, positive below the integer limit. The identity
does not make the second-order error vanish: its order $\kappa^2h^2$ and coefficient $\FS$ are unchanged, but its
order in $V$ rises from one to two. With $p_r=(xp_x+yp_y)/r$, for $I=0$,
\begin{multline}
\tilde H-\Heff\equiv\tfrac12\kappa^2h^2\Big(\frac{2\pi N}{\Phi}\Big)^2\FS\;V'(r)^2\\
\times\bigg[\frac{W_H^2}{1+\kappa W_H}+\frac{W_HW_{HH}\,(2+\kappa W_H)}{(1+\kappa W_H)^2}\,p_r^2\bigg]
\label{eq:remainder}
\end{multline}
modulo $\{\Heff,\cdot\}$. For $V=\tfrac k4r^4$ this is of order $k^2$, where the octupole's error off the plane,
Eq.~\eqref{eq:keff}, is of order $k$. The same argument removes every term of $\tilde H-\Heff$ that is linear in $V$
(each is $f\,\mathrm{ad}_{H_1}^nV$ with $f$ a function of $H_1$ and $L$), so for an axisymmetric kick and a round beam
the invariant error is of second order in $k$ at every order in $h$ and $\varepsilon$. In the plane $y=p_y=0$, where
$W_L=0$, Eq.~\eqref{eq:remainder} holds for any $V$ with $V'\to\partial_xV$, and it is what the tune test of
Sec.~\ref{sec:numerics} measures there for both potentials. For a round KV beam it holds for any $V$, in or out of
the plane:
\begin{equation}
\tilde H-\Heff\equiv\tfrac12\kappa^2h^2\Big(\frac{2\pi N}{\Phi}\Big)^2\FS\,\frac{\Omega_0^2}{1-\kappa\Omega_0}\,
|\nabla V|^2 .
\label{eq:remainderKV}
\end{equation}

Compared with the octupole off the plane, the axisymmetric kick lacks the part $-16W_L^2\langle V\rangle$ of
Eq.~\eqref{eq:ell2}, of first order in $V$, and keeps a remainder that the octupole also has. The missing part comes
from the rotation of the $x$--$y$ plane at the rate $W_L$, which turns the angular pattern of the octupole; the same
rotation is what breaks $L$ for the octupole. The second invariant and the smaller error have one origin. The gain is
of order $16W_L^2/(W_H^2k\langle r^2\rangle)$: large for weak kicks and in the halo, of order one in the core of a
strong kick. The map at fixed $L$ is a family of two-dimensional maps, so its invariant curves are barriers and there
is no Arnold diffusion~\cite{DanilovRCB1996}; and for $k>0$ the octupole's saddles are absent. Neither property
depends on the arrangement of the kicks; deep SC matching decides how closely the map at fixed $L$ follows $\Heff$.

\paragraph*{Non-round beams.} The cancellation needs an axisymmetric twist as well as an axisymmetric potential. For
an upright flat KV beam, $W=-\Omega_xJ_x-\Omega_yJ_y$, the averaged bracket of the octupole is no longer a rescaling of
$\langle V\rangle$ but contains the Montague term $3k(\Omega_x-\Omega_y)^2\Lambda$, with
$\Lambda=\tfrac14(S_2^2-L^2)$. Then the best single magnet changes: a skew octupole, whose saddles lie on the beam axes,
turns the bracket into the rescaling $-(\Omega_x-\Omega_y)^2\langle V\rangle$, the analog of the KV result for a round
beam. In a Gaussian beam the $\Lambda$ dependence of $W$ mixes the two, and a beam whose aspect ratio varies along the
cell breaks $L$; Sec.~\ref{sec:synth} shows how the SC coherence decides which target commutes.

\section{Realizing an axisymmetric potential with Maxwellian fields}\label{sec:synth}

\subsection{Synthesis from normal multipoles}
A thin normal $2n$-pole at a point with beta functions $\beta_x$, $\beta_y$ has, in normalized coordinates,
\begin{equation}
V_\rho\propto\beta_x^n\,\mathrm{Re}\big(x+i\sqrt\rho\,y\big)^{2n},\qquad \rho=\beta_y/\beta_x,
\label{eq:Vrho}
\end{equation}
which is harmonic only for $\rho=1$: Laplace's equation constrains each magnet in its own coordinates, not the sum of
magnets at different $\rho$.

\begin{proposition}[polar separability from normal multipoles]\label{prop:synth}
For any $n+1$ distinct ratios $\rho_0,\dots,\rho_n$ there are unique weights $w_i$ with
\begin{equation}
\sum_{i=0}^n w_i\,\mathrm{Re}\big(x+i\sqrt{\rho_i}\,y\big)^{2n}=\big(x^2+y^2\big)^n .
\end{equation}
For octupoles ($n=2$) at $\rho=1/9$, $1$ and $9$ the weights are $27/16$, $-17/24$ and $1/48$.
\end{proposition}
\noindent\textit{Proof.} Matching the coefficients of $x^{2n-2j}y^{2j}$ gives the Vandermonde system
$\sum_iw_i\rho_i^j=(-1)^j\binom nj/\binom{2n}{2j}$, $j=0,\dots,n$. \qed

\smallskip
Sums with different $n$ give any $V(r^2)$ with Maxwellian fields (Fig.~\ref{fig:synth}). A single octupole has an
$x^2y^2$ coefficient of $-6$ times the geometric mean of its $x^4$ and $y^4$ coefficients, whereas $r^4$ needs $+2$, so
at least one family has the opposite sign; the principle is that of the separate Landau octupole families of
colliders, used with equal tunes. For the symmetric family $\rho=1/R$, $1$, $R$ at equal $\sqrt{\beta_x\beta_y}$, the
gross strength relative to a single round octupole of the same normalized $k$ is
\begin{equation}
G(R)=\sum_i|w_i|\rho_i=\frac13+\frac{16R}{3(R-1)^2}:
\label{eq:gross}
\end{equation}
$11$ at $R=2$, $4.3$ at $R=3$, $1.6$ at $R=6$, and below one for $R>9.9$. A small beta contrast is paid for by
cancelling members, and every error of a member is amplified by the same factor.

\begin{figure*}[t]
\includegraphics[width=0.95\textwidth]{figs/v6/fig_synth.pdf}
\caption{(a)--(c) Normalized potentials of three normal octupole families at $\beta_y/\beta_x=1/9$, $1$ and $9$ with
weights $27/16$, $-17/24$ and $1/48$, each times $\tfrac14$; each is harmonic in its own physical coordinates. (d)
Their sum, $r^4/4$. Panels (a)--(d) span $|x|,|y|\le1.2$; each has its own color scale, symmetric about zero (red
positive, blue negative; dashed contours negative). (e) Gross strength~\eqref{eq:gross} of the symmetric family $1/R$,
$1$, $R$ relative to a single round octupole; the dot marks $R=9$.}
\label{fig:synth}
\end{figure*}

\subsection{Co-timing and requirements}\label{sec:cotiming}
The members must act at the same integrator time. Members separated by phase advances that are multiples of $\pi$ in
\emph{both} planes act as one kick, since a $\pi$ advance flips the sign of $(x,y)$, which the even potentials ignore.
The connecting sections carry SC of their own, which acts between members that individually do not commute with $W$
and breaks $L$ at first order in their SC unless they are short and strongly focusing. When exact co-timing is
impossible, a weaker condition suffices at leading order in the SC: members that share the SC time of the kick they
replace, but not its betatron phase, reproduce the averaged $r^4$ form, provided the weights are solved with the
offset $\Delta$ of each member's $y$ phase relative to its $x$ phase included. Off momentum, the members should sit at
zero dispersion (a shifted $r^4$ is not axisymmetric), the chromaticities should be equal (the chromatic twist is then
round), and the chromatic beta beat changes the ratios $\rho_i$ at $O(\delta)$, with a remainder amplified by $G$.

\subsection{When is $r^4$ the right target?}\label{sec:coherence}
In a real ring the SC is generated all around the cell, and the relative phase of the two planes at a slice need not
match that at the kicks. With $\Delta_s$ the offset (in turns) of the $y$ phase of slice $s$ relative to the kick
frame and $g_s$ its SC weight, define the SC coherence $\mathcal C=\sum_sg_se^{4\pi i\Delta_s}/\sum_sg_s$. At first
order in the SC the quartic part of the averaged round SC in the kick frame is, modulo functions of $H_1$,
\begin{equation}
\bar W_4\propto S_1^2+\mathrm{Re}\big[\mathcal C\,(S_2-iL)^2\big].
\label{eq:coherence}
\end{equation}
For $\mathcal C=1$ this is $H_1^2-2L^2$, a function of $L$, and the commuting potential is $r^4$; for $\mathcal C=0$ it
is an uncoupled shape without a $2Q_x-2Q_y$ term; for $\mathcal C=-1/3$ the plain round octupole commutes with it.
The axisymmetric target is natural where the planes advance in step, i.e., where $\beta_x\approx\beta_y$ along most
of the ring.

\section{Numerical validation}\label{sec:numerics}

\subsection{Setup and observables}
The toy model is the lattice of Sec.~\ref{sec:model} with uniform $\beta$, and every element is an exact flow. The kicks
are the octupole and the ideal $r^4$ kick with $k\sigma^2=0.011$ ($k=0.5$, $\sigma=0.15$), whose saddles lie at
$9.4\sigma$. The twists are the KV twist $W=-\Omega_0H_1$, applied at all amplitudes, and the round Gaussian twist
$\tilde W$, normalized to $\Omega_0=1$, so that $\kappa\Omega_0$ is the smooth fractional tune depression of the core.
The lattices of Table~\ref{tab:designs} run at equal $h$ and $\kappa$; as references we add a single kick per cell and
the continuous channel, the exact flow of $H_1+V+\varepsilon W$ over the phase $h$ with a T-insert of $N=2$ turns. The
reference flow of $\Heff$ is a sixth-order composition of exact sub-flows. A launch at $r\sigma$ has
$H_1=r^2\sigma^2/2$.

A point-by-point comparison of the cell map with the smooth flow, or the spread of $\Heff$ along an orbit, measures the
removable part of $\tilde H-\Heff$ together with the rest. We use instead observables that no change of coordinates
alters:
\begin{enumerate}
\item \emph{Tune at fixed action.} The plane $y=p_y=0$ is invariant under every element, so it carries a map of one
degree of freedom whose invariant curves have a rotation number $\nu$ and enclose an action $J$, both invariant under
symplectic changes of coordinates. We obtain $\nu$ by frequency analysis~\cite{Laskar1993} of $x-ip_x$ over 4096 cells,
refined by a least-squares fit of the invariant curve with 12 harmonics, which also gives $J$. The twist part of the
tune error is the change of $\nu-\nu_{\Heff}(J)$ from $\kappa=0$ to $\kappa$; its \emph{first-order part},
$\delta\nu_{\rm odd}=\tfrac12[\delta\nu(\kappa)-\delta\nu(-\kappa)]$, cancels the pure error and every even power of
the twist. The fits resolve tune differences below $10^{-16}$ per cell, and comparing tori at a common launch point
biases the first-order part by at most $5\%$. In this plane $L=0$ and the two potentials coincide.
\item \emph{Tune at fixed $L$} ($r^4$ only). At fixed $L$ the cell map is a map of one degree of freedom in $(r,p_r)$
[Proposition~\ref{prop:axi}(i)]; the same analysis of $r-ip_r$ at $L=0.55H_1$ gives a radial rotation number and
action.
\item \emph{Map error after a change of coordinates (4D).} The one-cell map is compared with the smooth flow conjugated
by $e^{X_{bW}}e^{X_{c\{V,W\}}}e^{X_{gG_2}}$, with $b$, $c$, $g$ fitted at each $\kappa$, for six launches with
$L=0.55H_1$ at different azimuths and radial phases. Fits at $\pm\kappa$ separate the parts even and odd in $\kappa$.
The test bounds what this family of changes of coordinates cannot remove.
\end{enumerate}

\subsection{Tune at fixed action: first and second order}
Figure~\ref{fig:tunes} shows the twist part of the tune error per cell at $3\sigma$. The part odd in $\kappa$,
$a\kappa+b\kappa^3+\dots$, contains besides the first-order term a $\kappa^3$ term from the second-order term on the
$\kappa$-dependent tori; we obtain $a$ from $\kappa\Omega_0=0.05$ and $0.1$ and compare the second-order part,
$\delta\nu-a\kappa$, with the prediction $(h/2\pi)\,\partial_J\langle\delta H\rangle$ from Eq.~\eqref{eq:inv}.
\begin{itemize}
\item \emph{First order.} For the single kick the first-order part scales as $h^3$ and agrees with
$(\kappa h^2/24)\{V,\{V,W\}\}$ to $4\%$ at $1\sigma$ ($12\%$ at $3\sigma$ and $h=0.3$). For Yoshida-3, Suzuki-5 and T7
it scales instead as $h^{4.93}$ to $h^{4.98}$, the first-order term of degree five. Yoshida-3 exceeds Suzuki-5 by
$31$, the ratio of their degree-five remainders, and T7 is a further $6$--$9$ times smaller. That of the channel is
below $3\times10^{-4}$ of its second-order part.
\item \emph{Second order: $\FS$ ranks the lattices.} Divided by $\FS$, the second-order part with KV SC at $h=0.1$,
$3\sigma$ and $\kappa\Omega_0=0.1$ is $(1.51$--$1.55)\times10^{-8}$ for all three lattices, although $\FS$ spans a factor
of 95; the channel, $\FS=1/12$, gives $6.4$ times T7, the ratio of their mismatches.
\item \emph{Agreement.} The second-order part agrees with the prediction to within $1.5\%$ for the channel, $2\%$ for
Suzuki-5 and T7 and $2$--$9\%$ for Yoshida-3, for both SC models, both radii and $h=0.1$ and $0.2$; the deviations grow
as $h^2$. With Gaussian SC the second-order part at $3\sigma$ is $45$ times smaller than with KV SC, the first-order part
only five times, so that at $h=0.2$ the degree-five first-order part of T7 reaches $94\%$ of its second-order part.
\item \emph{The $r^4$ kick at fixed $L$.} Off the plane the bracket averaged over the tori of $\Heff$ is
$-\langle\{V,G_2\}\rangle$, of second order in $k$. The second-order part agrees with the prediction to within $2\%$
for Suzuki-5 and T7 and $0.6\%$ for the channel, and divided by $\FS$ it is the same for all lattices: the $r^4$
remainder is ranked by the mismatch as the octupole's error is in the plane.
\end{itemize}

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/v6/fig_tunes.pdf}
\caption{Tune error at fixed action for Yoshida-3, Suzuki-5, T7, the single kick and the channel in the invariant plane
$y=p_y=0$. (a) KV and (b) round Gaussian SC, $h=0.1$, $3\sigma$: twist part against $\kappa\Omega_0$; guides of slope 1
(dotted) and 2 (dashed). (c) Ratio of measured to predicted against the size of the prediction. Circles: second-order
part against Eq.~\eqref{eq:inv} [Eq.~\eqref{eq:inv2} for the channel]; crosses: first-order part of the single kick;
KV filled, Gaussian open, $h=0.1$ and $0.2$, $1\sigma$ and $3\sigma$. Squares and plus signs: the $r^4$ kick at fixed
$L=0.55H_1$. (d) First-order part $|a|\kappa$ at $\kappa\Omega_0=0.1$, KV, $3\sigma$, against $h$; guides $h^3$
(dash-dotted) and $h^5$ (dashed).}
\label{fig:tunes}
\end{figure*}

\subsection{Second order in four dimensions: octupole against $r^4$}
Off the plane, $W_L\neq0$ and the octupole's second-order error has the part~\eqref{eq:keff}, of first order in $k$,
which the $r^4$ kick removes. Figure~\ref{fig:conj} compares the two potentials with the 4D map error, an upper bound
after the fitted change of coordinates.
\begin{itemize}
\item \emph{Octupole.} The part even in $\kappa$ is proportional to $\FS$, the same per unit $\FS$ for Yoshida-3,
Suzuki-5, T7 and the channel, and linear in $k$ ($k^{1.05}$ for $k=0.25$--$1$), as Eq.~\eqref{eq:keff} is. Adding $G_2$
lowers it by at most $5\%$: this part is not removable.
\item \emph{$r^4$.} The even part is $14$--$20$ times smaller at $3\sigma$ and $3$--$11$ times at $1\sigma$. Against $k$
it is a term in $k^2$, the remainder $-\{V,G_2\}$ ranked by $\FS$, plus a term linear in $k$ that is not ranked by
$\FS$; being linear in $V$, that term is a change of coordinates outside the fitted family.
\item \emph{Single kick.} Its residual is linear in $\kappa$, from its first-order error, and the $r^4$ kick lowers it
by only $1.3$--$1.4$: a different potential does not remove a first-order error.
\end{itemize}

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/v6/fig_conj.pdf}
\caption{One-cell map error in 4D after the optimal change of coordinates generated by $W$, $\{V,W\}$ and $G_2$, round
Gaussian SC, six launches with $L=0.55H_1$, $h=0.2$. (a) Octupole and (b) $r^4$ against $\kappa\Omega_0$, $1\sigma$,
$k=0.5$. (c), (d) Second-order part, the part of the residual even in $\kappa$ (fits at $\pm\kappa$), at
$\kappa\Omega_0=0.16$. (c) Against $\FS$ at $k=0.5$: octupole filled, $r^4$ open; $1\sigma$ circles, $3\sigma$
triangles; lines $\propto\FS$. (d) Against the kick strength $k$ at $1\sigma$, octupole (filled circles) and $r^4$ (open
squares) for each lattice: the octupole follows the guide $\propto k$, its first-order-in-$k$ error~\eqref{eq:keff};
the $r^4$ kick lies below it and steepens toward the guide $\propto k^2$ of its remainder~\eqref{eq:remainder}. The
octupole's error falls in proportion to $k$ and that of $r^4$ faster, so the gain of the axisymmetric kick grows as
the kicks weaken.}
\label{fig:conj}
\end{figure*}

\subsection{Step size and the sign of the step}\label{sec:negnum}
To test larger and negative steps we take the two seven-kick steps of the UMER lattices of Part~II
(Sec.~\ref{u:sec:lattices}), designed with SC weights equal to the number of FODO cells per segment: T7Ux3, which runs at $h=-0.398$ with its half turns in the segments where
$a_k>0$, and T7U+x3, its counterpart at $h=+0.398$ (Appendix~\ref{app:coeffs}). Here they are uniform-$\beta$ toy
cells, for which T7Ux3 has $I=-0.0023$ and $\FS=0.0127$, and T7U+x3 $I=+0.0030$ and $\FS=0.0250$. Figure~\ref{fig:steps}
shows three results.
\begin{itemize}
\item \emph{Step size} [Fig.~\ref{fig:steps}(a), (b)]. At $|\kappa|\Omega_0=0.05$ and $|h|=0.1$, the even
(second-order) part agrees with the degree-three prediction to within $3\%$ for Yoshida-3, Suzuki-5, T7 and
T7Ux3, at $1\sigma$ and $3\sigma$ and for both SC models; T7U+x3 is $10$--$12\%$ low. The departures grow as $h^2$
(for T7, $0.4\%$ at $0.1$ and $5$--$6\%$ at $0.4$). At $|h|=0.4$ the prediction still holds to $7\%$ for Suzuki-5
and T7 and to $27$--$33\%$ for Yoshida-3, whose steps are the longest. It fails for the step-sign cells: the even
part of T7Ux3 is $1.26$--$1.38$ times its prediction, and that of T7U+x3 falls through zero and changes sign. The odd
(first-order) part of the step-sign cells, whose $I$ is small but not zero, is $1.14$--$1.18$ times its prediction
for T7Ux3 and $1.8$ times for T7U+x3 at $|h|=0.1$, and $3.2$--$3.7$ and $9.3$--$9.7$ times at $0.4$. The excess over
the prediction scales close to $h^5$, as the degree-five first-order term of the $I=0$ lattices does
(Sec.~\ref{sec:numerics}); with $|I|\approx0.003$ that term overtakes the degree-three one between $|h|=0.1$ (T7U+x3) and $0.3$ (T7Ux3).
\item \emph{Reach} [Fig.~\ref{fig:steps}(c)]. Relative to the octupole tune shift per step, which does not depend on
$\kappa$ since $h_{\rm eff}k'=hk$, the total error of T7Ux3 at $3\sigma$ with KV SC grows from $3.3\times10^{-4}$
without SC to $1.1\times10^{-3}$ at an SC tune shift of $0.20$ per step and $5.2\times10^{-3}$ at $0.38$
($|h_{\rm eff}|$ at $89\%$ of $\pi$). The positive step T7U+x3 reaches $7.2\times10^{-4}$ at $0.051$ per step, $81\%$ of
its bound. For a comparable error the negative step reaches four times farther in SC.
\item \emph{Resonance crossings.} Tracking T7Ux3 for 4096 steps with the core cell tune from $0.063$ to $0.481$, the
only resonance seen with KV SC is the cell tune $\tfrac14$: one four-dimensional launch grows in $H_1$ by a factor of
$8.4$, in a stopband narrower than $0.0065$ in cell tune, while the tunes $\tfrac18$, $\tfrac16$, $\tfrac13$, $\tfrac38$
and the approach to the half-integer leave no growth above the $9\%$ variation of $H_1$ that the octupole itself causes.
With Gaussian SC, whose amplitude-dependent tune detunes each resonance, no crossing shows; no launch was lost.
\end{itemize}
A negative step thus extends the reach in SC per step by a factor of about $3$ to the first-order resonance and nearly
$7$ to the half-integer limit, at the price of a pure error that grows with $|h_{\rm eff}|$.

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/v6/fig_steps.pdf}
\caption{Step size and sign of the step, uniform $\beta$. (a) Part of the twist tune error even in $\kappa$ (second order) and
(b) part odd in $\kappa$ (first order), measured over the degree-three prediction, at $|\kappa|\Omega_0=0.05$ and
$3\sigma$, against the step $|h|$; (a) for Yoshida-3, Suzuki-5, T7 and the step-sign cells T7Ux3 ($h<0$) and T7U+x3
($h>0$), (b) for the step-sign cells only, since the $I=0$ lattices have no degree-three first-order term. Filled KV,
open Gaussian; crosses: opposite sign to the prediction.
(c) Total tune error at fixed action at $3\sigma$ at the physical sign of $\kappa$, relative to the octupole
tune shift per step, against the core SC tune shift per step; filled KV, open Gaussian. Dashed: integer and
half-integer limits, $h/2\pi$ for T7U+x3 and $\tfrac12-|h|/2\pi$ for T7Ux3; dotted: the first-order resonance
$\tfrac14-|h|/2\pi$ of T7Ux3.}
\label{fig:steps}
\end{figure*}

\subsection{What the sizes mean, and the dynamic aperture}\label{sec:toyda}
The tune errors are small. At $3\sigma$ with KV SC, $h=0.1$ and $\kappa\Omega_0=0.1$, the octupole shifts the tune by
$6\times10^{-4}$ per cell, and the second-order twist error is $3\times10^{-5}$ of that for Yoshida-3 and
$3\times10^{-7}$ for T7. The tune at fixed action measures the coefficients by which the cell departs from $\Heff$; the
same terms, through their angle-dependent parts, drive resonances whose effect on the beam needs tracking. A measured
variation of an invariant along an orbit at one location, such as the $0.9\%$ to $6.5\%$ of Ref.~\cite{Ruisard2019},
mixes three things: it evaluates $H_1+V$, which the smooth SC system does not conserve; it includes the displacement of
the tori at the observation point, which is of first order in the SC for every lattice and harmless; and it includes
the invariant error, the only part that depends on deep SC matching.

We tracked the DA of the cells of Table~\ref{tab:designs}, the single kick and the continuous
channel (16 thin slices) with the octupole, $h=0.2$ and Gaussian SC up to $\kappa\Omega_0=0.5$: 12 rays in the first
quadrant, radial step $0.25\sigma$, $10^4$ cells. The \emph{survival DA} of a ray is the last radius before the first lost
particle, and its \emph{GALI DA} the last radius before the first chaotic particle, one whose generalized alignment
index GALI$_2$~\cite{Skokos2007} falls below $10^{-8}$; we report the median over the rays and the worst ray. The DA does not follow the coefficients. Without SC every cell has
a median GALI DA of $8.0\sigma$ and a worst ray of $7.0$--$7.25\sigma$, set by $H_1+V$ below the saddles. At
$\kappa\Omega_0=0.5$ the median of every cell with discrete kicks falls to $7.4$--$7.5\sigma$, the same to within half a
grid step, although their mismatch spans a factor of 240 and the single kick has a first-order error instead; only
the channel keeps $7.9\sigma$, for reasons we have not identified. The worst ray scatters by up to $1.25\sigma$ between
cells with no ordering by mismatch, as a narrow chaotic layer does when one ray crosses it and another misses it, and the
survival DA is $6.75$--$7.25\sigma$ for every cell. The DA edge lies at $6$--$8\sigma$, where the SC tune shift of a
Gaussian beam is a few percent of the core's and the twist errors are weak: at these steps and SC the coefficients rank
how closely a lattice follows $\Heff$ in the core and the bulk of the beam, not its DA, which is set where the SC
is weak, whereas the halo mechanism that motivates the method acts where it is strong.

\section{Comparison at fixed space charge per radian}\label{sec:fixedeps}

For uniform $\beta$ the SC per radian $\varepsilon$ belongs to the beam, $\varepsilon\Omega_0=\Delta Q_{\rm sc}/Q$, and
each added turn adds SC without integrator time:
\begin{equation}
\kappa=\varepsilon\Big(1+\frac{2\pi N}{h}\Big).
\label{eq:kappaN}
\end{equation}
The integer limit~\eqref{eq:stab} becomes
\begin{equation}
\varepsilon\Omega_{\max}<\frac{h}{h+2\pi N},
\label{eq:epsmax}
\end{equation}
$4.6\times10^{-2}$ for $N=1$ and $2.3\times10^{-2}$ for $N=2$ at $h=0.3$; a tune shift of $0.5$ in a ring of tune $5$ is
$\varepsilon\Omega_0\approx0.1$. With a positive step and added turns the method is therefore confined to moderate SC,
and a single added turn doubles the reach. A negative step, with $\Phi=2\pi N-|h|$, gives
\begin{equation}
\varepsilon\Omega_{\max}<\frac{\pi-|h|}{2\pi N-|h|}\qquad(h<0),
\label{eq:epsmaxneg}
\end{equation}
$0.23$ for $N=2$ and $|h|=0.3$, ten times the bound for $h=+0.3$, and $0.10$ below the first-order cell resonance.

Fixing both the beam ($\varepsilon$) and the target ($\kappa$) fixes each lattice's step,
\begin{equation}
h_L=\frac{2\pi N\varepsilon}{\kappa-\varepsilon}\propto N .
\label{eq:hL}
\end{equation}
The pure error then grows as $h_L^4\propto N^4$ and the second-order twist error as $2\pi^2\varepsilon^2N^2\FS$, so added
turns are paid for twice, and the figure of merit for the twist error is $N^2\FS$: $4.93$ for Yoshida-3, $1.42$ for
Suzuki-5, $0.052$ for T7 and $1/48$ for T7-1, which has one added turn and runs at half the step. The last column of
Table~\ref{tab:designs} gives the total tune error at $\varepsilon\Omega_0=2.33\times10^{-3}$ and $\kappa\Omega_0=0.1$.
Yoshida-3 is dominated by its pure error; T7 is $23$ times below it at $1\sigma$, while at $3\sigma$ Suzuki-5, with its
smaller pure error, beats T7 by a factor of two; T7-1 is $17$ and $37$ times below T7 at $1\sigma$ and $3\sigma$ and leads
at both radii, also per radian of phase. The channel, as 32 slices, is comparable to T7 at $1\sigma$ and $11$--$37$ times
above T7-1; the single kick is dominated by its pure error ($3.9\times10^{-8}$ and $3.2\times10^{-6}$). Subtracting the
pure error at the same step leaves twist parts ordered by $N^2\FS$, with the ratio of Suzuki-5 to T7, $14$ and $23$ at the
two intensities, approaching the ratio $27$ of their $N^2\FS$ as the step shrinks. In this limit the pure error at the
larger step is the main obstacle, and a single added turn is the better choice.

\section{Off-momentum particles and chromaticity}\label{sec:chrom}

\paragraph*{Chromaticity is a linear twist.} With the kicks at zero dispersion, an off-momentum particle meets the same
kicks and differs only in its linear transport. In the smooth approximation the chromatic phase accrues with the
physical phase, and segment $k$ advances plane $u$ by $\phi_k(1+c_u\delta)$ with $c_u=2\pi\xi_u/\Phi$; the extra rotation
commutes with $H_1$, so it is a twist, the KV twist with smooth strength
\begin{equation}
\kappa_{\xi,u}=-\frac{2\pi\xi_u\delta}{h},
\label{eq:kxi}
\end{equation}
and the off-momentum target $\Heff(\delta)=(1-\kappa_{\xi,x})J_x+(1-\kappa_{\xi,y})J_y+V+\kappa W$ is again conserved.
For equal chromaticities the chromatic twist is round and an axisymmetric lattice keeps $L$ off momentum.

\paragraph*{First-order achromatic lattices.} Since $I$ and $\FS$ do not depend on the twist, a lattice with $I=0$ is
first-order achromatic at degree three, for every $\delta$ and jointly with the SC; at second order the two twists act
through their sum, with a cross term $\propto\kappa\kappa_\xi$ and coefficient $\FS$. A lattice with $I\neq0$ has a
first-order chromatic error that differs from particle to particle and that retuning corrects for one momentum only.
A composition keeps $I=0$ for chromatic weights $\partial\phi_k/\partial\delta$ of any distribution; a lattice with kick
offsets must be checked on them. The effect is not small: for the 2.5-MeV protons of IOTA,
$\sigma_\delta=1.3\times10^{-3}$~\cite{Banerjee2025}, and with a natural chromaticity of about $-11/-7$ per turn and the
channel step $h=2\pi\cdot0.3$, $\kappa_\xi\approx0.05/0.03$ at $1\sigma_\delta$, comparable to the SC strengths studied
here. In the toy tests the twist part of the tune error with chromaticity added to Gaussian SC is a parabola in
$\kappa_\xi$ whose size follows $\FS$: at $\kappa_\xi=\pm0.1$, T7 is $50$--$160$ times below Yoshida-3.

\paragraph*{Requirements.} A thin octupole's normalized strength scales as $\beta^2$, so unequal chromatic beta beats at
the kicks perturb the fourth-order conditions at $O(\delta)$; equal beat at the kicks is a separate linear-optics
requirement. A kick at dispersion $D$ acts at $z+\eta\delta\,\hat e_x$, $\eta=D/\sqrt\beta$; with equal $\eta$ at every kick
the lattice integrates the shifted potential with unchanged order, but the octupole's quadrupole feed-down splits the
off-momentum tunes by $(3hk/2\pi)\sum_jb_j\eta_j^2\delta^2$ per cell, so $D\sigma_\delta\ll\sigma_\beta$ is needed.

\section{Discussion of Part I}\label{sec:discussion}

\paragraph*{Danilov--Nagaitsev octupole rings.} A ring with one continuous octupole channel of phase $h=2\pi\nu_{\rm ch}$ and a
T-insert is the exact flow over the channel followed by an excess twist at the cell ends: no first-order SC error at any
degree, and $\FS=1/12$. A ring with a single thin octupole has a first-order error instead. At equal SC per cell T7 has a
$6.4$ times smaller second-order twist error than an ideal channel, but the ideal channel has no pure integrator error, and
at $3\sigma$ its whole error is below the pure error of T7. A thin-kick lattice provides compactness, kicks at sites a
ring can offer, periodicity, and the choice of a negative step, which an insert of positive phase cannot make. The
channel's SC amplification is $\Phi/h=Q/\nu_{\rm ch}$, so $\kappa\Omega_0\approx\Delta Q_{\rm sc}/\nu_{\rm ch}$, and the
integer limit reads $\Delta Q_{\rm sc}<\nu_{\rm ch}$: for the UMER design ($\nu_{\rm ch}\approx0.13$,
$\Delta Q_{\rm sc}=0.005$--$0.008$)~\cite{Ruisard2019} $\kappa\Omega_0\approx0.04$--$0.06$, and for the IOTA channel
($\nu_{\rm ch}=0.3$) the design tune shift of $0.5$ for protons~\cite{Banerjee2025} lies beyond the bound
$\Delta Q_{\rm sc}<0.3$, in line with their finding that the core crosses the integer above about $0.3$.

\paragraph*{Rings for distributed kicks.} Distributed kicks need sites with equal phase advances and round beta
functions in both planes, and SC that is close to a round twist; a FODO-like ring of identical cells provides both
(Part~II). In IOTA, whose beta functions differ strongly outside the nonlinear inserts, the coherence is about $0.5$ and
$L$ is not an invariant of the averaged SC; there the only integrable schemes are those that use the channel locations
rather than distributing the kicks around the ring, and the octupole with its single invariant $\Heff$ is the natural
target for distributed kicks.

\paragraph*{Scope of the twist model.} Section~\ref{sec:twist} conjugated the flow of $H_1+\varepsilon U$ to that of
$H_1+\varepsilon W_\varepsilon$, with $W_\varepsilon=W+O(\varepsilon)$ and a $G$ independent of the phase. For SC uniform
in phase the same $G$ serves every segment, and the frozen-SC cell map is $e^{X_G}\mathcal M'e^{-X_G}$, where $\mathcal M'$
is the twist-model cell with $V$ replaced by $V'=V+\varepsilon\{V,\Psi\}+O(\varepsilon^2)$ and $W$ by $W_\varepsilon$. $V'$
depends on the momenta, so the kick of $\mathcal M'$ is not thin; the results above use only the Lie algebra and hold for
it. The frozen-SC cell therefore has the same coefficients $I$ and $\FS$ and an error of the same order, with $V$ and $W$
renormalized at relative order $\varepsilon$; for KV SC, $e^{X_G}$ is the change to the SC-depressed beta function. SC
per radian that varies along the cell, as in any ring whose beta function is not uniform, needs different transformations
$G_k$ for the segments, whose mismatch acts at each kick as an extra thin kick generated by $\Psi$, of first order in the
variation and of zero sum over the cell. We have no general bound for this term, and the results of Part~I are exact
only in the uniform-$\beta$ limit; Part~II compares frozen and twist SC in a ring whose beta functions vary along the cell.

\partheading{II}{Application to the University of Maryland Electron Ring}

\section{UMER as a test bed}\label{u:sec:intro}

UMER~\cite{UMEROverview}, a 10-keV electron ring of $11.52$~m built to study SC-dominated beams, consists of 36
identical FODO cells. Its quadrupoles can be retuned so that segments of whole cells realize the phases of a
fourth-order scheme with round kick points, and the scheme can be solved with SC weights equal to the cell counts, so
that $I=0$ and the mismatch is small for the real weights. Its matched beam is round and its two planes advance
together, so the averaged SC is close to round and $r^4$ is close to the commuting target of Sec.~\ref{sec:coherence}.
Ruisard \textit{et al.}~\cite{Ruisard2019} designed a 25-cm octupole channel for it, whose strength we adopt.

We compare, at equal octupole strength and octupole time, a single thin octupole, an idealized octupole channel, two
deep SC-matched lattices of 18 thin kicks, T7Ux3 and T7U+x3, which differ in the sign of their integrator step, and
r4a, a realizable approximation to axisymmetric kicks. Two unmatched three-step rings separate deep SC matching from
periodicity. The beta functions vary along every cell, so the SC per radian is not uniform and the twist model is not
exact (Sec.~\ref{sec:discussion}). Frozen SC is therefore our main model. We also track twist SC, the model in which the
lattices were designed: where the two agree, the result is set by the kick placement and the optics; where they differ,
by the variation of the SC along the ring that only the frozen model has.

\paragraph*{Conventions.} In Part~II a \emph{cell} is a 0.32-m UMER FODO cell and the integrator cell of Part~I is a
\emph{step}. A ring of $M$ identical steps advances the smooth system by the \emph{octupole time} $T=Mh$ per turn. We
quote $I$ and $\Var$ of Eq.~\eqref{eq:general} with the whole turn as the cell and the SC weights of the UMER optics;
for three identical steps $\Var$ is one ninth of its value per step. The continuous channel has $I=0$ and
$\Var=0.080$. With $M$ steps per turn the limits~\eqref{eq:stab} and~\eqref{eq:stabneg} on the core tune shift
$\dqsc$ of the ring become
\begin{gather}
\dqsc<\frac{Mh}{2\pi}\quad(h>0),\nonumber\\
\dqsc<M\Big(\frac12-\frac{|h|}{2\pi}\Big)\quad(h<0);
\label{u:eq:bound}
\end{gather}
for three steps with $|h|/2\pi=0.063$ they are $0.19$ and $1.31$. Equivalently, $h>0$ puts the ring tune just above an
integer, toward which SC pushes the core, and $h<0$ just below one; our comparisons cannot separate the two
descriptions.

Section~\ref{u:sec:lattices} describes the lattices and Sec.~\ref{u:sec:model} the tracking model.
Section~\ref{u:sec:results} gives the DA with SC, Sec.~\ref{u:sec:errors} with errors, and Sec.~\ref{u:sec:high}
follows the designs to extreme SC and tests where the frozen model holds, and Sec.~\ref{u:sec:selfcons} checks the
frozen results with a field that follows the beam.

\section{Lattices}\label{u:sec:lattices}

\paragraph*{Common parameters.} All cases use 10-keV electrons ($B\rho=338.9$~G\,cm), $2.5~\mu$m rms emittance in
both planes, $\sigma_\delta=10^{-3}$, and an octupole strength $k\sigma_N^2=0.01$ ($k=4000$~m$^{-1}$), that of
Ruisard's channel~\cite{Ruisard2019}; the unstable fixed points of $H_1+V$ are then at $10\sigma$. The emittance
is that of the 60-$\mu$A beam of Ref.~\cite{Ruisard2019}, which has $\dqsc\approx0.16$ in our rings. All rings
have the same octupole time, $|T|/2\pi=0.19$ per turn. Since rescaling $z\to z/\sqrt k$ removes $k$ from
$H_1+V$, equal $|T|$ and $k$ compare the lattices at equal nonlinear content. The octupoles raise the tune with
amplitude on the $x$ axis; the other polarity is equivalent for T7Ux3 under frozen SC and worse for the channel.
Table~\ref{u:tab:params} collects the lattice parameters and Fig.~\ref{u:fig:lattice} the optics.

\paragraph*{Channel and single octupole.} The channel case idealizes Ruisard's insert~\cite{Ruisard2019} at a
larger channel phase: a round waist with $\beta^*=0.184$~m, a 25-cm channel with gradient $\propto\beta^{-3}$
tracked as 25 thin slices, insert phase $0.19$ and ring tune $Q_x=Q_y=7.19$. The single octupole is one thin kick
at the channel center with the channel's integrated strength, a model of a lumped octupole rather than hardware.
Both have $M=1$ and $h>0$; their core reaches the integer at $\dqsc=0.19$.

\paragraph*{T7Ux3.} Each of $M=3$ identical 12-cell steps per turn is a palindromic fourth-order composition of
seven kicks separated by segments of $(0,3,1,2,2,1,3,0)$ cells with
$n=(0,\tfrac12,0,\tfrac12,\tfrac12,0,\tfrac12,0)$ added turns, $h=-0.398$ and $Q=5.81$
(Table~\ref{tab:coeffs}). The coefficients satisfy the fourth-order conditions and $I=0$ and minimize $\Var$ within
the phase range of the UMER quadrupoles; with uniform cells no three- or four-step scheme exists. The end kicks of
neighboring steps merge, leaving six kicks per step (Table~\ref{u:tab:kicks}). With the SC weights of the matched optics, $I=-4\times10^{-6}$ and
$\Var=1.43\times10^{-3}$ per turn, 56 times below the channel. MAD-X~\cite{MADX} matching gives the segment
phases in both planes, round beta functions and equal normalized dispersion $D/\sqrt\beta=0.090$ at all kicks,
$\beta_{\max}=1.26/1.33$~m and quadrupole strengths within the present range. The strongest kick needs
$17$~T/m$^3$, $0.34$~A on a 3.57-cm UMER printed-circuit octupole~\cite{Ruisard2019}. The kick sites are the drifts
between QF and QD, which now hold steerers and diagnostics; 15 items would have to move.

\paragraph*{T7U+x3.} The same search with $h>0$ gives segments of $(0,2,3,1,1,3,2,0)$ cells,
$n=(0,\tfrac12,\tfrac12,0,0,\tfrac12,\tfrac12,0)$ and $Q=6.19$ (Table~\ref{tab:coeffs}), with $I=1.5\times10^{-5}$ and $\Var=2.60\times10^{-3}$ per turn. Its optics have round beta functions at all kicks
but not equal dispersion, and its kicks are stronger (peak $53$~T/m$^3$). It has the step length, octupole time,
periodicity and approximate matching of T7Ux3 and the step sign and fractional tune of the channel. It is not a
sign-only twin of T7Ux3: its $\Var$, central-kick weight and optics differ as well.

\paragraph*{Y3+x3 and Y3x3.} To separate matching from periodicity we add rings of three identical Yoshida-3
steps~\cite{Yoshida1990}, each the fourth-order composition $(x_1,x_0,x_1)$ of second-order steps,
$x_1=1/(2-2^{1/3})$, with four three-cell segments and kicks at cells 3, 6 and 9. Y3+x3 ($h>0$) has the tune of
T7U+x3 and Y3x3 ($h<0$) that of T7Ux3. They have $I=0$ but $\Var=0.054$ per turn, 21 times that of T7U+x3. Their
kicks need up to $460$~T/m$^3$; they are model ablations, not hardware proposals.

\paragraph*{r4a.} An exact $r^4$ kick (Proposition~\ref{prop:synth}) needs at least three normal octupoles at different $\beta_y/\beta_x$ and the
same betatron phase in both planes; two such sites in UMER are at least 2.6 cells apart, one T7Ux3 kick spacing,
so exactly co-timed clusters do not fit. By Sec.~\ref{sec:cotiming} the members need only share the SC time of
the kick, here a cell. r4a replaces
each T7Ux3 kick by a cluster of the same $r^4$ strength: octupole windings at the QF center before the kick and the
QD center after it ($\pm8$~cm) and a member at the kick point, with weights solved neglecting the $y$--$x$ phase
offsets inside a cluster. The QF--QD beta ratio is only $1.8$--$2.1$, so the members are large and of opposite
sign: their gross strength is $7.9$ times that of T7Ux3 for a net $-0.15$ times [Fig.~\ref{u:fig:lattice}(d)], of the order of the factor $G(2)=11$ of
Eq.~\eqref{eq:gross}. For the T7Ux3 optics the coherence $\mathcal C$ of Eq.~\eqref{eq:coherence} is $0.89$,
close to the value $1$ at which $r^4$ commutes with the averaged SC. In a
model ring with twist SC at $\dqsc=0.1$ the secular drift of $L$, $\max|\Delta L|/H_1$ averaged over 64 turns,
is $0.01$--$0.04$ for r4a and $0.012$--$0.20$ for T7Ux3 from $1$ to $4\sigma$. As a reference we also tracked r4i,
an exact co-located $r^4$ kick at each T7Ux3 site, which is not realizable in UMER; it conserves $L$ to $10^{-13}$
under twist SC and keeps every particle on the grid regular to $9\sigma$ under frozen SC up to $\dqsc=0.3$. With
$h<0$, the tune-raising polarity realizes $H_1-\tfrac k4r^4$ (Sec.~\ref{sec:sign}), whose saddle circle at $10\sigma$ lies outside the
grid.

\begin{table}[t]
\caption{Kicks of one step (three identical steps per turn). $b_j|h|$: normalized weight of the merged kick;
$\mu$: phase from the step start (both planes); $\beta$ round at every kick; $G_3L$: integrated gradient, with
$B_y+iB_x=G_3(x+iy)^3$.}\label{u:tab:kicks}
\begin{ruledtabular}
\begin{tabular}{rrrrrr}
cell & $b_j|h|$ & $\mu$ [$2\pi$] & $\beta$ [m] & $D$ [m] & $G_3L$ [T/m$^2$] \\
\colrule
\multicolumn{6}{l}{T7Ux3 ($h=-0.398$, $Q=5.81$)}\\
0 & $+0.1804$ & $0.0000$ & $0.780$ & $0.079$ & $+0.402$ \\
3 & $+0.0875$ & $0.4652$ & $0.533$ & $0.066$ & $+0.418$ \\
4 & $-0.0013$ & $0.6052$ & $0.270$ & $0.047$ & $-0.025$ \\
6 & $+0.0451$ & $0.9683$ & $0.314$ & $0.050$ & $+0.620$ \\
8 & $-0.0013$ & $1.3314$ & $0.310$ & $0.050$ & $-0.019$ \\
9 & $+0.0875$ & $1.4714$ & $0.445$ & $0.060$ & $+0.599$ \\
\colrule
\multicolumn{6}{l}{T7U+x3 ($h=+0.398$, $Q=6.19$)}\\
0 & $+0.1843$ & $0.0000$ & $0.450$ & $-0.053$ & $+1.236$ \\
2 & $-0.0099$ & $0.3845$ & $0.296$ & $0.112$ & $-0.153$ \\
5 & $+0.0075$ & $0.8733$ & $0.275$ & $0.010$ & $+0.134$ \\
6 & $+0.2184$ & $1.0317$ & $0.394$ & $-0.042$ & $+1.909$ \\
7 & $+0.0075$ & $1.1900$ & $0.271$ & $0.008$ & $+0.139$ \\
10 & $-0.0099$ & $1.6788$ & $0.289$ & $0.113$ & $-0.160$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/umer_v3/fig_lattice.pdf}
\caption{Optics of the rings. (a) Channel ring, $Q=7.19$: beta functions and $10\times$ dispersion; the 25-cm
channel (shaded) is centered at $s=0$, where the single octupole sits. (b) T7Ux3 ring, $Q=5.81$, and (c) T7U+x3
ring, $Q=6.19$, three identical 12-cell steps each; vertical lines mark the 18 kicks, all at round beta. (d)
Integrated octupole strength $G_3L$ of the T7Ux3 kicks and of the r4a members (QF winding before, kick-point
member, QD winding after each kick).}
\label{u:fig:lattice}
\end{figure*}

\begin{table*}[t]
\caption{Lattice and octupole parameters. $G_3$ for the thin kicks is $G_3L$ over a 3.57-cm board, for the r4a
windings over the 5.16-cm quadrupole. $I$ and $\Var$ per turn with the real SC weights. Spread: range of the
frame-independent tunes of the particles inside the worst-ray GALI DA without SC.}
\label{u:tab:params}
\begin{ruledtabular}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllllll}
 & single oct. & channel & T7Ux3 & T7U+x3 & r4a & Y3+x3 & Y3x3 \\
\colrule
Tunes $Q_x=Q_y$ & $7.19$ & $7.19$ & $5.81$ & $6.19$ & $5.81$ & $6.19$ & $5.81$ \\
Integrator step $h$ & $+1.19$ & $+1.19$ & $-0.398$ & $+0.398$ & $-0.398$ & $+0.398$ & $-0.398$ \\
$\beta_{x,\max}/\beta_{y,\max}$ [m] & $2.43/2.40$ & $2.43/2.40$ & $1.26/1.33$ & $0.76/0.74$ & $1.26/1.33$ & $0.69/0.67$ & $0.73/0.71$ \\
Natural $\xi_x/\xi_y$ & $-8.7/-9.0$ & $-8.7/-9.0$ & $-6.3/-7.7$ & $-6.4/-7.1$ & $-6.3/-7.7$ & $-6.4/-7.0$ & $-5.8/-6.5$ \\
Octupoles & 1 thin & 25-cm channel & 18 thin & 18 thin & 54 (18 clusters) & 9 thin & 9 thin \\
$\beta$ at octupoles [m] & $0.184$ & $0.184$--$0.26$ & $0.27$--$0.78$ & $0.27$--$0.45$ & $0.18$--$1.26$ & $0.24$--$0.26$ & $0.24$--$0.26$ \\
$D$ at octupoles [m] & $0.034$ & $0.034$ & $0.047$--$0.079$ & $-0.053$--$0.113$ & $0.038$--$0.100$ & $0.05$--$0.07$ & $0.05$--$0.07$ \\
Peak $G_3$ [T/m$^3$] & $1070$ & $220$ & $17$ & $53$ & $71$ (windings $\leq27$) & $466$ & $396$ \\
Gross $\sum|G_3L|$ [T/m$^2$] & $38.3$ & $38.3$ & $6.24$ & $11.2$ & $49.6$ & $128$ & $109$ \\
First-order coefficient $I$ & $\neq0$ & $0$ & $-4\times10^{-6}$ & $1.5\times10^{-5}$ & $\approx0$ & $0$ & $0$ \\
$\Var$ per turn & -- & $0.080$ & $0.0014$ & $0.0026$ & $0.0011$ & $0.054$ & $0.054$ \\
Periodicity $M$ & 1 & 1 & 3 & 3 & 3 & 3 & 3 \\
SC bound on $\dqsc$, Eq.~\eqref{u:eq:bound} & $0.19$ & $0.19$ & $1.31$ & $0.19$ & $1.31$ & $0.19$ & $1.31$ \\
Second invariant & no & no & no & no & approx.\ $L$ & no & no \\
Spread in GALI DA, no SC & $0.043$ & $0.065$ & $0.061$ & $0.061$ & $0.057$ & -- & -- \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\section{Tracking model}\label{u:sec:model}

\paragraph*{Ring.} The tracker propagates normalized coordinates as linear rotations by the phase advances of the
MAD-X optics between thin elements. Off-momentum runs use the periodic optics of the Polymorphic Tracking Code
(PTC) in MAD-X~\cite{MADX} at $\delta=\pm10^{-3}$, with the octupoles about the dispersive closed orbit.
Closed-orbit errors keep the full feed-down of the displaced octupoles.

\paragraph*{Frozen SC} applies the field of a rigid two-dimensional Gaussian with the bare-optics beam sizes,
$\sigma_x^2=\beta_x\epsilon+(D\sigma_\delta)^2$ and $\sigma_y^2=\beta_y\epsilon$, as thin
Bassetti--Erskine kicks~\cite{BassettiErskine1980} at about 300 slices per turn, normalized so that the mean
small-amplitude tune shift of a coasting beam is $-\dqsc$. It contains everything that depends on $s$: the
harmonics of the SC gradient, the non-round beam between the kicks and the coherence of the $2Q_x-2Q_y$ driving;
in a ring of $M$ identical steps only harmonics $p\equiv0\pmod M$ survive. It has no self-consistency and no
coherent response. It is the standard model for incoherent resonance studies~\cite{Franchetti2003} and agrees
with particle-in-cell simulation where the emittance grows by less than about
$15\%$~\cite{Oeftiger2022,Kornilov2008}; Secs.~\ref{u:sec:high} and~\ref{u:sec:selfcons} test where this holds
for UMER.

\paragraph*{Twist SC} applies one phase-averaged round-Gaussian twist $W(H_1,L)$ per segment between octupole
locations, with strength proportional to the segment's share of the SC. It conserves $L$ and commutes with $H_1$.

\paragraph*{Dynamic aperture.} We use the survival and GALI DA of Sec.~\ref{sec:toyda}. Test particles start on
12 rays in the first quadrant of the $(x,y)$ amplitude plane with 40 radii up to $9\sigma$ (step $0.23\sigma$)
and zero momenta, and are tracked for 20\,000 turns, after which GALI$_2<10^{-8}$ means
$\lambda_1-\lambda_2\gtrsim10^{-3}$ per turn. An isolated chaotic particle between two regular neighbors is
ignored. Adjacent points of the SC scans differ by up to
$\pm0.5\sigma$ in median DA without a change of mechanism, and we take $0.5\sigma$ as the uncertainty of a
median. The error runs that break the four-fold symmetry of the optics use 12 rays over the full circle and are
compared with the nominal ring on the same rays. Frequency-map analysis~\cite{Laskar1990,Papaphilippou2014} is
not used: with equal tunes and round optics its per-plane tunes depend on the frame, and under frozen SC it reports
diffusion at $2$--$3\sigma$ on orbits whose GALI$_2$ stays of order one.

\section{Dynamic aperture with space charge}\label{u:sec:results}

Figure~\ref{u:fig:da} shows the three DA measures against $\dqsc$ under frozen SC, and Table~\ref{u:tab:da} lists
them for both SC models and all rings at $\dqsc=0$, $0.1$, $0.2$ and $0.3$.

\begin{figure}[t]
\includegraphics[width=\columnwidth]{figs/umer_v3/fig_da.pdf}
\caption{Worst-ray GALI DA, median GALI DA and worst-ray survival DA against the core tune shift, frozen SC,
20\,000 turns. Open markers: rings with $h>0$ past the crossing of their core with the integer at $\dqsc=0.19$
(dotted). The T7Ux3 core crosses $5.5$ at $0.31$. $9\sigma$ is the edge of the grid.}
\label{u:fig:da}
\end{figure}

\begin{table*}[t]
\caption{Worst-ray GALI DA / median GALI DA / worst-ray survival DA [$\sigma$], first-quadrant rays, frozen and
twist SC. Values in parentheses: core past the integer.}\label{u:tab:da}
\begin{ruledtabular}
\begin{tabular}{llllll}
 & SC model & $\dqsc=0$ & $0.1$ & $0.2$ & $0.3$ \\
\colrule
\input{figs/umer_v3/tab_da.tex}
\end{tabular}
\end{ruledtabular}
\end{table*}

\paragraph*{T7Ux3 keeps its DA.} Up to $\dqsc=0.3$ its worst-ray GALI DA stays at $5.4$--$7.4\sigma$, its median
at $7.5$--$8.6\sigma$ and its survival DA at $7.0$--$7.4\sigma$. The dip of the worst ray at $0.08$ is one ray
crossing a thin chaotic band at $5.5$--$6.5\sigma$. Past the half-integer crossing at $0.31$ the worst ray drops to
$4.1$--$4.5\sigma$, while up to $\dqsc=0.5$ the median eases only to $7.0$--$7.8\sigma$ and the survival DA to
$6.5$--$7.0\sigma$ (Sec.~
ef{u:sec:high}), still inside the range where the frozen model is a fair guide.

\paragraph*{Rings with $h>0$ reach the integer.} Without SC the channel has the largest median DA, $8.1\sigma$, and
the single octupole $7.5\sigma$. With SC the channel's median falls to $6.6\sigma$ at $\dqsc=0.1$ and both are
at $6.2$--$6.8\sigma$ at $0.15$. From $0.19$ their core is past the integer and the GALI DA collapses, while the
survival DA declines more slowly, to $3.8\sigma$ at $0.4$. As $\dqsc$ approaches $0.19$ the SC enhancement
of the octupole in the core, $1/(1-\dqsc/0.19)$, grows to $2.1$ at $0.1$ and $4.8$ at $0.15$; this sets the common
limit, but not the fast changes at low SC, where the enhancement at the DA edge is a few percent and the DA moves
with the position of the edge tunes relative to thin chaotic layers. The single octupole, with a first-order SC
error, does as well as the channel, which has none, so the first-order error does not set the DA here, as it did not in the uniform-$\beta$ cells of
Sec.~\ref{sec:toyda}.

\paragraph*{Ablation: periodicity, not matching.} T7U+x3 has the channel's step sign and fractional tune and the
periodicity and matching of T7Ux3. Without SC its DA equals that of T7Ux3. Up to $\dqsc=0.15$ its worst ray falls
to $4.7$--$6.1\sigma$, as the channel's does, while that of T7Ux3 rises; its median is $6.9$--$8.3\sigma$, between
the two; and its survival DA, $6.5$--$7.2\sigma$, is up to $1.35\sigma$ above the channel's at $0.15$. Of the median
advantage of T7Ux3 over the channel it recovers $51\%$ at $\dqsc=0.05$ and $33\%$ at $0.1$ and $0.15$, and none of
the worst-ray advantage; under twist SC it recovers more of the median, nearly all at $0.05$ and $52\%$ at $0.15$.
Past $0.19$ its GALI DA collapses as the channel's does, while its survival DA stays at $5.9$--$6.5\sigma$ to $0.4$.
Deep SC matching does not carry a ring with $h>0$ past its integer.

The unmatched Y3+x3, with the tune, step length and periodicity of T7U+x3 and 21 times its mismatch, does as well:
from $\dqsc=0.01$ to $0.15$ its median is $7.2$--$8.4\sigma$, $0.3\sigma$ above that of T7U+x3 on average, with
the same worst ray and survival DA (Table~\ref{u:tab:da}). The part of the advantage that T7U+x3 recovers therefore
comes from the three-fold periodicity, not from deep SC matching. The one sign of the matching is Y3x3, the unmatched
counterpart of T7Ux3 at $h<0$: its median is at or below that of T7Ux3 at seven of eight points from $0.01$ to
$0.3$, by $0.35\sigma$ on average, and its survival DA falls behind as SC grows, by $0.45\sigma$ at $0.1$ and
$0.9\sigma$ at $0.3$. No single point exceeds one and a half uncertainties of a median, but the sign is
consistent, and under twist SC the two rings agree to $+0.1\sigma$ on average with no trend
(Sec.~\ref{u:sec:twist}).

\paragraph*{r4a: the cost of a second invariant.} The buildable clusters give a flat DA, $5.9$--$6.1\sigma$ on the
worst ray and $6.3$--$6.5\sigma$ in median at every $\dqsc$ to $0.4$, under both SC models. Without SC this is
$0.5\sigma$ and $1.35\sigma$ below T7Ux3; with SC the median gap is $1.7$--$2.1\sigma$ at $0.1$--$0.3$. The ideal
r4i at the same sites keeps the whole grid, so the deficit belongs to the realization: the phase offsets inside a
cluster, which the weights neglect, the non-round members, and the gross strength, $7.9$ times that of T7Ux3, with
which every residual acts. We have not separated them. Launches with angular momentum,
$\mathbf p=(2-\sqrt3)\,\hat z\times\mathbf r$ so that $L/H_1=0.5$, give r4a the same DA as $L=0$ launches to
within one grid step at $\dqsc=0$--$0.3$, as a conserved $L$ requires. T7Ux3 loses $0.2$--$0.8\sigma$ of median
DA at $L=0.5H_1$, and the channel $0.45$--$0.9\sigma$, with no loss that grows steadily with SC. What r4a gains
from its second invariant at moderate SC is thus a DA that does not depend on SC or on $L$, at a level below that
of T7Ux3; at extreme SC it survives longer (Sec.~\ref{u:sec:high}).

\paragraph*{The median gain of T7Ux3 with SC.} The median DA of T7Ux3 is larger with SC than without, by up to
$0.8\sigma$ from $\dqsc=0.02$ on. The dilution of the octupole by the negative step does not account for it: the
median edge lies at $8$--$9\sigma$, where the SC tune shift is about $6\%$ of the core's. Launches with $L=0.5H_1$
do not have the gain, a random correlated closed orbit removes it while a three-fold-periodic orbit keeps it
(Sec.~\ref{u:sec:errors}), and quadrupole errors keep it. It needs the three-fold symmetry of the octupole pattern;
we have not traced the chaotic layer involved.

\paragraph*{Tune spread and invariant variation.} The octupole tune spread inside the GALI DA, measured with the
frame-independent tune $\nu_H=\arg\sum_n\langle z_n,z_{n+1}\rangle/2\pi$ against the ring without octupoles, grows
as the square of the DA edge and so restates the worst-ray DA: $0.05$--$0.08$ for T7Ux3 up to $\dqsc=0.3$. Inside
$3\sigma$ the spread is $0.0118$ for the channel, T7Ux3 and T7U+x3 without SC; it falls with SC in the rings with
$h<0$ ($0.0095$ for T7Ux3 at $0.1$) and rises in those with $h>0$ below their integer ($0.012$--$0.014$ at $0.1$).
Ruisard's invariant variation~\cite{Ruisard2019}, $\mathrm{std}(H_1+V)/\langle H_1+V\rangle$ over a matched
Gaussian beam, which mixes the three effects of
Sec.~\ref{sec:toyda}, is $1$--$3.5\%$ under frozen SC at $\dqsc=0.05$--$0.1$ in every ring but T7U+x3 ($6$--$7\%$ at $0.1$), on
orbits that stay regular,
and it does not rank the rings by DA: $3.1\%$ for T7Ux3 and $2.2\%$ for the channel at $0.1$.

\subsection{Twist against frozen SC}\label{u:sec:twist}
The twist results, in Table~\ref{u:tab:da}, separate what the frozen results owe to kick placement and optics from
what they owe to realistic SC.
\begin{itemize}
\item \emph{Where the models agree.} For T7Ux3 they agree to within $0.6\sigma$ in median and $0.45\sigma$ on the
worst ray up to $\dqsc=0.3$, and the channel and the single octupole agree as closely at $0.1$. The DA edge lies at
$6$--$9\sigma$, where SC is weak, so below the integer the DA of every ring is set by its octupole layout and
optics. The flat DA of r4a and its deficit to T7Ux3 are the same in both models.
\item \emph{The integer for $h>0$.} Under frozen SC the GALI DA of the rings with $h>0$ collapses at $\dqsc=0.2$.
Under twist SC the worst ray goes at $0.2$--$0.25$ and the median only at $0.3$--$0.35$, and survival is kept.
The difference is consistent with the harmonics of the frozen SC gradient driving the integer crossing, which the
twist does not contain; in both models the limit is set by the side of the integer.
\item \emph{Matching.} The Y3x3 deficit of Sec.~\ref{u:sec:results} appears only under frozen SC. If real, the
matching of T7Ux3 adds DA only when the SC varies along the ring, which the twist model, in which it was
designed, does not contain.
\item \emph{Tune error at low SC.} In the invariant plane $y=p_y=0$, the tune at fixed action under twist SC
follows the degree-three prediction of Eq.~\eqref{eq:general} to within $40\%$ for the channel; in the three-step rings
it is set instead by first-order terms of degree five, $1$--$3.4\%$ of the error of an unmatched step, which matching
at degree three does not control. Under frozen SC two terms appear that the twist does not have: a change of the
octupole detuning linear in $\dqsc$, of the sign of the step, and a second-order error that is $8$--$10$ times
larger in the three-step rings than in the channel. We have not found that either term moves the DA.
\item \emph{Invariant variation.} Under twist SC the variation of the conserved $\Heff$ stays at its zero-SC value,
$0.1\%$ for T7Ux3 up to $\dqsc=0.3$, while that of $H_1+V$ grows because it omits $\kappa W$. We attribute the
larger values under frozen SC to a displacement of the tori by the SC that varies along the ring, since the
orbits stay regular; we have not tested this attribution.
\end{itemize}

\section{Orbit, momentum and quadrupole errors}\label{u:sec:errors}

We model, without SC and under frozen SC at $\dqsc=0.1$ (Fig.~\ref{u:fig:errors}):
\begin{itemize}
\item \emph{a correlated closed orbit}: 36 random dipole kicks, one per cell, scaled to $0.2$~mm rms over the
octupole locations, Ruisard's tolerance~\cite{Ruisard2019}, five seeds, and a systematic $+0.2$-mm offset at every
octupole, a three-fold-periodic orbit with the same rms;
\item \emph{independent offsets} of $\pm0.2$~mm in $x$ and $y$ at every octupole location (every r4a member), five
seeds, which model misalignments of the magnetic centers;
\item \emph{quadrupole errors}: $0.3\%$ rms in gradient and 1~mrad rms in roll at every quadrupole, three seeds,
with the frozen beam sizes of the error optics;
\item \emph{a momentum offset} $\delta=\pm10^{-3}$ on the PTC off-momentum optics.
\end{itemize}
T7U+x3 was not run with errors.

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/umer_v3/fig_errors.pdf}
\caption{Median GALI DA and survival DA with errors, without SC (left) and with frozen SC at $\dqsc=0.1$ (right).
Filled circles: nominal; triangles: $\delta=\pm10^{-3}$; small dots and bar: independent offsets (seeds and mean;
channel and single octupole one draw). Full-circle rays, against their own reference (small open circle):
correlated closed orbits (diamonds, dashed bar: mean), systematic $+0.2$~mm (open diamond), and quadrupole errors
(squares, dotted bar: mean).}
\label{u:fig:errors}
\end{figure*}

\paragraph*{Correlated orbit.} Against the nominal ring on the same rays, a $0.2$-mm rms orbit costs, without SC,
$0.5\sigma$ of median DA in T7Ux3 ($0.3$--$0.7\sigma$ over the seeds), $0.4\sigma$ in r4a and $1.15\sigma$ in the
channel. Under frozen SC at $0.1$ the cost of T7Ux3 nearly doubles to $0.9\sigma$, that of the channel is
$0.9\sigma$ and that of r4a $0.5\sigma$; in survival DA the channel loses twice as much as T7Ux3. T7Ux3 keeps
$7.2$--$7.4\sigma$ of median DA, more than the channel and r4a have without errors. The extra cost under SC is the
loss of the median gain of Sec.~\ref{u:sec:results}: four of five random orbits remove it, while the systematic
offset keeps it. A random orbit gives the octupole feed-down harmonics that are not multiples of three; the
extra cost does not follow their size from seed to seed, so we cannot name the resonance.

\paragraph*{Independent offsets} cost T7Ux3 $0.2$--$0.5\sigma$ of median DA and leave its worst ray in place. They
cost the channel, a single location, up to $1.7\sigma$ in one draw, following its $2.6$ times larger feed-down
per squared offset. They cost r4a $0.7\sigma$ under frozen SC: the feed-down of an offset octupole is first order
in the offset and the member strength, and the offsets of 54 members do not cancel as their design strengths do.
At the extreme-SC crossings of Sec.~\ref{u:sec:high} with all errors, a test beam in r4a grows $1.6$--$4.3$ times more
than in T7Ux3 on the same seeds, entirely through these offsets; matching the sensitivity of T7Ux3 would require
aligning the r4a members several times better than $0.2$~mm. An Earth-field orbit through the channel, steered to
minimize the feed-down, costs it less than a $0.2$-mm offset (median $6.5\sigma$ at $\dqsc=0.1$).

\paragraph*{Quadrupole errors} change the segment phases of T7Ux3 by $0.016$--$0.034$~rad rms, beat the beta functions
at the kicks by $2$--$6\%$, break the periodicity, and induce $|I|$ up to $9\times10^{-4}$ per turn, about $1\%$ of a
single kick's, while $\Var$ is unchanged. They cost T7Ux3 $0.6\sigma$ of median DA without SC and the same under
frozen SC at $0.1$ ($0.3$--$0.8\sigma$) and less at $0.2$, so the induced $I$, which acts only through SC, does not
show, and the median gain with SC survives. At $\dqsc=0.3$, at the edge of the $5.5$ band the errors open
(Sec.~\ref{u:sec:high}), two of three seeds lose $1.5\sigma$. The channel loses $0.8\sigma$ without SC and
$0$--$0.3\sigma$ under SC in median, but up to $2.9\sigma$ on the worst ray; r4a changes by at most a grid step up
to $0.1$. With these errors T7Ux3 keeps the largest median DA at every $\dqsc>0$: $7.4$--$7.9\sigma$ at $0.1$,
against $6.4$--$6.75\sigma$ for the channel and $6.3$--$6.4\sigma$ for r4a.

\paragraph*{A momentum offset} of $10^{-3}$ moves T7Ux3 by less than $0.45\sigma$ in every measure; the channel and
the single octupole change by up to $1.1\sigma$, mostly downward.

\section{Extreme space charge}\label{u:sec:high}

\paragraph*{The crossings.} With $Q=5.81$, the core of T7Ux3 crosses $5.5$ at $\dqsc=0.31$ and $5.0$ at $0.77$. We
followed T7Ux3 and r4a under frozen SC until their DA fell below $3\sigma$ (Fig.~\ref{u:fig:high}). At the two
crossings the core loses no particles: three identical steps drive only harmonics $p\equiv0\pmod3$ of the SC
gradient, those at $p=10$ and $11$ are $10^{-5}$ of the mean, and the one-turn matrices show no stopband. The grid
does lose particles: the median GALI DA of T7Ux3 eases from $8.0\sigma$ at $0.3$ to $5.3$--$5.9\sigma$ at
$0.8$--$1.0$, as the step tune passes nonlinear resonances of the step map that the octupoles drive ($6Q=33$,
$4Q=21$, $6Q=30$), while r4a stays at $6.2$--$6.5\sigma$ in median up to $1.0$.

\paragraph*{The end of the DA.} Bound~\eqref{u:eq:bound}, $\dqsc<1.31$, is the ring tune $4.5$, the $2Q=9$ band
driven by the allowed $p=9$ harmonic of the SC gradient. The frozen core sits in this band at $\dqsc=1.06$--$1.40$;
from $1.1$ the core is chaotic, the worst-ray GALI DA of both rings is zero and the median follows by $1.2$, while the core particles saturate near
$1.1\sigma$ and are not lost. Survival then separates the two: T7Ux3 keeps $4.5\sigma$ at $1.1$ and falls below
$3\sigma$ by $1.3$, while r4a keeps $5.4$--$5.6\sigma$ to $1.3$ and $4.5\sigma$ at $1.4$, and falls below
$3\sigma$ by $1.6$. The confinement comes from the regular motion outside the chaotic core, which the clusters
keep longer. This is the one regime in which the approximate second invariant gives r4a an advantage; it lies
where the frozen model is no longer reliable (below), so it is a hint, to be tested with particle-in-cell simulation.

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/umer_v3/fig_high.pdf}
\caption{Median GALI DA and worst-ray survival DA of T7Ux3 and r4a with frozen SC to $\dqsc=2$. Dotted: core
crossings of $5.5$ and $5.0$; dash-dot: the coherent $2Q=11$ of the rms envelope; bracket: the frozen core in the
$2Q=9$ band, the step half-integer $|h_{\rm eff}|=\pi$. Shading: where the frozen model needs caution
($0.6$--$0.8$), is questionable ($0.8$--$1.2$) and is not self-consistent ($\geq1.2$). The nominal $\dqsc$
overstates the effective SC by $8\%$ at $0.3$ to $25\%$ at $1.4$.}
\label{u:fig:high}
\end{figure*}

\paragraph*{Where the frozen model holds.} Three tests bound it. (i) A 3000-particle Gaussian beam with the frozen
field's own sizes keeps its rms emittance within $1\%$ up to $\dqsc=0.6$ and $2\%$ at $0.8$, and crosses $5.5$ and
$5.0$ with no change of profile; the growth is $3.5$--$4.4\%$ at $1.0$, $9$--$12\%$ at $1.2$ and $38$--$46\%$ at $1.4$. (ii)
Against the SC-matched rms envelope of a KV-equivalent beam, the frozen field's gradient error is $8\%$ at $0.3$,
$13\%$ at $0.6$ and $17$--$19\%$ at $0.8$--$1.0$; the frozen field is too strong, so the nominal $\dqsc$ overstates
the effective SC by that fraction. (iii) The envelope's mode tunes reach the coherent quadrupolar resonance $2Q=11$
at $\dqsc\approx0.84$~\cite{Sacherer1968,Baartman1998}, to which the frozen field cannot respond, while the envelope
shows nothing at the incoherent crossings at $0.31$ and $0.77$. The frozen model is therefore a fair guide below
$\dqsc\approx0.6$, questionable from $0.8$ and not self-consistent from $1.2$, where the core depletes and a real
beam's field would weaken. The collapse at $1.1$ and the survival lead of r4a are frozen-model results only. For the
2.5-$\mu$m beam, $\dqsc=1$ is about $0.37$~mA and the comparisons at $0.1$--$0.3$ are $37$--$110~\mu$A.

\paragraph*{Quadrupole errors at the crossings.} The errors of Sec.~\ref{u:sec:errors} open bands at $5.5$ and $5.0$
of median width $0.020$ in $\dqsc$, independent of the octupoles. A matched beam crossing $5.5$ in T7Ux3 grows by
less than $1\%$ (median of ten seeds): the unstable core detunes and saturates. At $5.0$ the quadrupole errors grow
it by $7$--$26\%$, and with orbit and octupole errors as well by a median of $18\%$, beyond the $15\%$ at which
frozen and self-consistent models diverge. The channel ring, not periodic, has wider bands at its crossings even
without errors, and its beam grows by $57\%$ between them.

\section{Self-consistent space charge}\label{u:sec:selfcons}

The frozen field cannot follow a beam that changes. To check the frozen results we tracked matched Gaussian beams
with a field that follows the beam every turn: the rms moments measured at the start of the turn are carried around
the ring by the rms envelope equations with the SC of the current sizes, which give the sizes of each frozen-SC
slice, and
the field shape is the measured radial density in normalized coordinates, pooled over four turns and applied as the
field of an elliptically symmetric beam. The label $\dqsc$ is the core tune shift of the initial beam, as in the
frozen model. The rings with $h>0$ (T7U+x3, the channel and the T7U+x3 optics without octupoles, $Q=6.19$) carry
$2\times10^4$ particles and those with $h<0$ (T7Ux3 and its optics without octupoles, $Q=5.81$) $4\times10^4$, for
4096 turns, 16384 for $h>0$ at $\dqsc=0.5$; particles beyond $15\sigma$ are removed. The turn-by-turn estimate of the
moments heats the beam as $1/N$, which we separated by repeating runs at $10^4$--$4\times10^4$ particles and by
holding the field fixed after three turns. Figure~\ref{u:fig:selfcons} shows $\dqsc=0.5$.

\paragraph*{Agreement with the frozen model.} At $\dqsc=0.15$ no ring changes its emittance by more than $0.5\%$. The
rings with $h<0$ stay quiet to $\dqsc=0.5$, as test (i) of Sec.~\ref{u:sec:high} found for the frozen field: the
emittance changes by less than $1\%$ ($+0.5\%$ extrapolated to large $N$), the core keeps its full tune shift
[Fig.~\ref{u:fig:selfcons}(c)], and the far tail grows no faster than the numerical heating. The rings with $h>0$
change once the label passes the bound $0.19$ at which they lose their DA under frozen SC: at $\dqsc=0.25$, $0.35$
and $0.5$ their emittance grows by $3$--$5\%$, $23$--$26\%$ and $87$--$99\%$, alike with and without octupoles
[Fig.~\ref{u:fig:selfcons}(a)]. As in Sec.~\ref{u:sec:results}, the sign of the step sets the limit.

\paragraph*{Re-equilibration.} The growth stops. At $0.35$ T7U+x3 reaches its final emittance by turn $500$ and then
drifts by $0.08\%$ per $1000$ turns once the numerical heating is removed; at $0.5$ the transition takes $90$
(T7U+x3), $2700$ (channel) and $6000$ turns (no octupoles), and continued with the field held fixed every end
state at $0.35$ and $0.5$ keeps its emittance within $0.4\%$ over 2048 turns. Every beam with $h>0$ ends with a core
tune shift of $0.15$--$0.21$, near the bound $0.19$ whatever its label, and an rms-equivalent shift of
$0.12$--$0.135$ [Fig.~\ref{u:fig:selfcons}(c)]: it spreads until its core tunes reach the integer. The profile flattens
[Fig.~\ref{u:fig:selfcons}(b)], $\langle I^2\rangle/\langle I\rangle^2$ with $I=J_x/\epsilon_x+J_y/\epsilon_y$ falls
from $1.5$ toward the KV value $1$ ($1.2$ at $0.5$), and the octupoles add no far tail in the rms units of the beam.
The flattening matters: with the field shape held Gaussian the emittance grows by a similar amount, but the core tune
shift stays at $0.255$, beyond the bound. Apart from $6$ of $2\times10^4$ particles at the aperture in the rings with
octupoles at $0.5$, no particle is lost.

\paragraph*{What the model leaves out.} The model makes the rms sizes and the radial profile self-consistent, but not
the azimuthal structure of the beam, resonant islands or coherent modes beyond the envelope, and it has no
longitudinal motion. Its numerical heating limits what it can say about tails: with the field held fixed the
invariants of every ring show no diffusion, so the slow tail growth seen at fixed $N$ is numerical, but a physical
growth smaller than that heating would go unseen. The results
suggest that a beam pushed past the integer with $h>0$ re-equilibrates at a larger emittance; whether the transient
forms a halo, and what loss it causes in a real ring, needs particle-in-cell simulation.

\begin{figure*}[t]
\includegraphics[width=0.98\textwidth]{figs/eldred2/fig_sc4.pdf}
\caption{Self-consistent SC at $\dqsc=0.5$: the field follows the rms sizes and radial profile of the beam every
turn. (a) rms emittance growth (mean of planes) against turn: $h>0$, T7U+x3, the channel and the T7U+x3 optics
without octupoles ($Q=6.19$), $2\times10^4$ particles; $h<0$, T7Ux3 and its optics without octupoles ($Q=5.81$),
$4\times10^4$ particles; dotted: T7U+x3 with the field shape held Gaussian. (b) Radial density at the end of the run
against the normalized radius $m$, with the initial Gaussian. (c) Incoherent tune depression of 300 particles against
initial amplitude, from the first (dots) and last $256$ turns (circles); line: the bound $0.19$ for $h>0$.}
\label{u:fig:selfcons}
\end{figure*}

\section{Conclusions}\label{sec:conclusions}

\paragraph*{Theory.} The sign of the step decides what SC does to the target: with $h>0$ it enhances the potential
until the core reaches the integer, and with $h<0$, which only thin kicks allow, it dilutes the potential, and the
limit moves to the half-integer of the step. A lattice with $I=0$ reproduces the dynamics of $\Heff$ to first order in
every twist at degree three, at every amplitude at once; its SC and chromatic frequency errors are $O(\kappa^2h^2\FS)$
instead of $O(\kappa h^2)$, plus degree-five first-order terms that short steps keep small. Fourth-order compositions
remove the first-order term and deep SC matching lowers $\FS$ to the granularity bound. These conditions cannot remove
chaos that belongs to $\Heff$ itself. The potential changes neither the limit nor the conditions; it
decides what the lattice reproduces: with the octupole a quasi-integrable system, with an axisymmetric $V$ and a round
beam an integrable one whose second invariant every element conserves and whose remaining SC error is of second order
in the kick strength.

\paragraph*{UMER.}
\begin{itemize}
\item \emph{T7Ux3 keeps its DA with SC.} Under frozen SC up to $\dqsc=0.3$ its median GALI DA is
$7.5$--$8.6\sigma$, its worst ray $5.4$--$7.4\sigma$ and its survival DA $7.0$--$7.4\sigma$; up to $0.5$ the median
stays at $7.0$--$8.6\sigma$ and the survival DA at $6.5$--$7.4\sigma$, while the worst ray falls to $4.1\sigma$ past
the half-integer crossing at $0.31$. It requires the weakest
magnets of all cases: 18 printed-circuit octupoles at up to $0.34$~A and new quadrupole settings for $Q=5.81$.
\item \emph{The side of the integer sets the reach.} The rings with $h>0$ lose their GALI DA as their core reaches
the integer at $\dqsc=0.19$. The negative step of T7Ux3 moves the bound to $1.31$, and its GALI DA lasts to about
$1.1$ in the frozen model.
\item \emph{Periodicity, not matching, below the integer.} T7U+x3 recovers a third to a half of the median advantage
of T7Ux3 over the channel under frozen SC, and the unmatched Y3+x3 as much. The only sign of a contribution of the
matching is a deficit of the unmatched Y3x3 under frozen SC, at the resolution of the tracking.
\item \emph{The second invariant.} r4a has a DA that does not change with SC or angular momentum, $1.35$--$2.1\sigma$
below T7Ux3 in median, because of its realization; it survives longer at extreme SC, where the frozen model is
no longer reliable, and it needs its members aligned several times better than $0.2$~mm.
\item \emph{Errors.} T7Ux3 keeps the largest median DA under a correlated $0.2$-mm orbit, independent offsets,
quadrupole errors of $0.3\%$ and 1~mrad, and momentum offsets of $10^{-3}$.
\item \emph{Twist against frozen SC.} Below the integer the two models give the same DA, set by the kick placement
and optics.
\item \emph{Self-consistent SC.} With a field that follows the rms sizes and radial profile of the beam, T7Ux3 stays
quiet to $\dqsc=0.5$, while beams in rings with $h>0$ past the integer grow in emittance, by $87$--$99\%$ at $0.5$,
until their core tunes reach it, and then settle without loss.
\end{itemize}

\paragraph*{Fidelity to $\Heff$ and the dynamic aperture.} In both parts the lattice coefficients rank how closely a ring
follows $\Heff$ in the core and the bulk of the beam, and not its DA. The SC error is carried by derivatives of the
twist, which fall off in the tails, while the DA edge lies where the SC is weak and is set by $H_1+V$, the sign of the
step and the periodicity of the ring. This differs from the vacuum comparison of an octupole channel with a single
thin octupole of the same integrated strength~\cite{AntipovOctupole2017}, where the integrator error of the single
kick, at a step of nearly $2$~rad, grows with the potential and reduces the DA. The UMER results show that deep SC
matching costs neither DA nor magnet strength, since T7Ux3 requires the weakest octupoles of the cases studied, while it
improves the fidelity to $\Heff$ in the core, where the halo mechanism acts; its effect on halo needs
particle-in-cell simulation to test.

\paragraph*{Limitations.} (i) The SC is frozen or phase averaged and the beam coasting; the self-consistent check of
Sec.~\ref{u:sec:selfcons} follows only the rms sizes and radial profile of the beam. In Part~I the beam is upright and of the same aspect ratio in every segment, and segments with different
generators add commutator words that the analysis does not treat. (ii) Only degree three is controlled: the
first-order terms of degree five are measured but their invariant part has not been analyzed, and for non-palindromic
weights the degree-four words of lattices with kick offsets are not analyzed. (iii) The tune tests are
one-dimensional; the octupole off the plane is tested only through the map error after a fitted change of
coordinates, an upper bound. (iv) The $r^4$ kick of the uniform-$\beta$ tests is ideal: exact, co-timed, without SC
inside the cluster; the UMER clusters are not, and the r4a windings need octupole fields inside the quadrupoles.
(v) All UMER octupoles are thin. The DA grid ends at $9\sigma$, close to the medians of T7Ux3, and the uncertainty of
a median, $0.5\sigma$, is estimated from the scatter of the scans.

\paragraph*{Open questions and outlook.} The positivity of $\FS$ relies on non-negative twist weights; elements that
produce a twist of the opposite sign, such as electron lenses acting as SC compensators~\cite{Stern2021}, would allow
$F(s)=s$ to be approached. The term from SC per radian that varies along the cell should be evaluated for a prescribed
$\beta(s)$; lattices can be designed jointly for $\FS$, the pure error and the degree-five first-order coefficient, or
with $I=0$ segment by segment, and hence for any weights; and the octupole's second-order error off the plane needs a
coordinate-free test. In UMER we have not traced the median gain of T7Ux3 with SC, the resonance by which a random
orbit removes it, the cause of the Y3x3 deficit, or which residual of the r4a clusters costs their DA; clusters
solved with the phase offsets included would test the last. Particle-in-cell tracking of matched and mismatched beams at $\dqsc=0.1$--$0.3$, which would test the effect of
deep SC matching on halo, of beams pushed past the integer with $h>0$, and of beams near $\dqsc=1$, and
thick-element models of the octupole boards are the next steps.

\appendix
\section{Proofs}\label{app:proofs}

\subsection{Transport of excess twists}
Let $\A_\varepsilon=\A+\varepsilon\C$ and $S_c=e^{\frac{ch}{2}\A_\varepsilon}e^{ch\B}e^{\frac{ch}{2}\A_\varepsilon}$, and
consider the composition
\begin{equation}
\mathcal M=e^{\delta n_m\C}S_{c_m}e^{\delta n_{m-1}\C}\cdots e^{\delta n_1\C}S_{c_1}e^{\delta n_0\C},
\qquad \delta=2\pi\varepsilon,
\label{eq:comp}
\end{equation}
with $\sum_jc_j=1$. Adjacent half-rotations merge, so this is the lattice of Eq.~\eqref{eq:map} with $b_j=c_j$,
$a_0=c_1/2$, $a_k=(c_k+c_{k+1})/2$, $a_m=c_m/2$: every kick sits at the center of its rotation window.

\begin{lemma}[transport of excess twists]\label{lem:transport}
Let $X=\A_\varepsilon+\B$ and $\log S_c=chX+(ch)^3E_3+O(h^5)$. Treating $\delta$ as independent of the $\varepsilon$ in
$\A_\varepsilon$,
\begin{multline}
\log\mathcal M=hX+h^3\Big(\sum_jc_j^3\Big)E_3\\
+\delta\sum_kn_k\Big\{\C+h\big(\tfrac12-F_k\big)[X,\C]\\
+h^2\Big[\tfrac1{12}-\tfrac12F_k(1-F_k)\Big][X,[X,\C]]\Big\}\\
+O(\delta h^3,\delta^2h,h^5).
\label{eq:transport}
\end{multline}
\end{lemma}
\noindent\textit{Proof.} At $\delta=0$, $\log\mathcal M_0=hX+h^3(\sum_jc_j^3)E_3+O(h^5)$~\cite{Yoshida1990,McLachlan1995}.
With $P_k$ the product of the factors to the right of the twist in segment $k$, $\log P_k=F_khX+O(h^3)$. To first order in
$\delta$, $\mathcal M=\mathcal M_0[1+\delta\sum_kn_kP_k^{-1}\C P_k]$ with $P_k^{-1}\C P_k=e^{-F_kh\,\mathrm{ad}_X}\C+O(h^3)$,
and the derivative of the logarithm gives Eq.~\eqref{eq:transport}. \qed

\smallskip
Every first-order twist term beyond $\delta N\C$ is a commutator with $X$ and is removed by a change of coordinates, which
is Corollary~\ref{cor:comp} at degree three. The neglected $O(\delta h^3)$ terms are the first-order terms of degree five.

\subsection{Proof of Proposition~\ref{prop:offsets}}
Let $g(F)=F(1-F)$. For a composition, $b_j(\tau_j-\tfrac12)=-\tfrac12[g(F_j)-g(F_{j-1})]$, and summation by parts in
Eq.~\eqref{eq:sums} gives $B_1+N/12=\tfrac12\sum_kn_kg(F_k)$ and $P_2=\sum_kn_kg(F_k)-N/6$, so $B_1=P_2/2$ and $I=0$. An
offset $d_j$ adds $\sum_jb_jd_j(T_j-N/2)$ to $B_1$ and leaves $P_2$ unchanged. \qed

\subsection{Proof of Lemma~\ref{lem:L2}}
With $S_j=T_j/N$, $F(s)=\sum_jb_j\Theta(s-S_j)$, so $\int F^2=\sum_{ij}b_ib_j(1-\max(S_i,S_j))$ and
$\int sF=\sum_jb_j(1-S_j^2)/2$. Write $\max(S_i,S_j)=\tfrac12(S_i+S_j)+\tfrac12|S_i-S_j|$, use $\sum b=1$ and
$\sum b_jS_j=\tfrac12$, and note that $S_j$ is non-decreasing because $n\ge0$. Collecting terms gives
$\int(F-s)^2=\sum_jb_jS_j^2-\tfrac16-\sum_{i<j}b_ib_j(S_j-S_i)$, which is Eq.~\eqref{eq:L2}. \qed

\subsection{Granularity bound}
On a twist segment of length $\ell_k$, $F$ is constant, and $\int(F-s)^2ds$ over the segment is smallest, $\ell_k^3/12$,
when $F$ equals the midpoint of the segment's $s$ interval; the end segments have $F=0$ or $1$ and contribute
$\ell^3/3$. For compositions, fourth order is the single condition $\sum_jc_j^3=0$, the vanishing of the midpoint and
trapezoid quadrature errors of $\int_0^1u^2du$ and $\int_0^1u(1-u)du$~\cite{Yoshida1990,Suzuki1990,McLachlan1995}.
Equations~\eqref{eq:ell2}, \eqref{eq:G2}, \eqref{eq:gross} and \eqref{eq:coherence} and the weights of
Proposition~\ref{prop:synth} were checked symbolically or on random phase-space points.

\section{Coefficients of the lattices}\label{app:coeffs}
The lattices are palindromic. Table~\ref{tab:coeffs} lists the first halves of $a_k$, $b_j$ and $n_k$ (in turns). With
the stored coefficients the fourth-order conditions and $I=0$ hold to $10^{-16}$; with the ten digits printed, to
$10^{-10}$. The half turns of T7 sit in segments 0, 2, 5 and 7, where $F=0$, $0.375$, $0.625$ and $1$; those of T7-1 in
segments 1 and 6 ($F=0.25$, $0.75$); those of T9-2 in segments 2, 4, 5 and 7 ($F=0.125$, $0.375$, $0.625$, $0.875$).
Yoshida-3 and Suzuki-5 are the compositions $c=(\gamma_1,\gamma_2,\gamma_1)$ and $c=(p_S,p_S,1-4p_S,p_S,p_S)$,
$p_S=1/(4-4^{1/3})$, with their added turns in the two segments adjacent to the central kick. The steps T7Ux3 and T7U+x3
have a first segment of zero length, so their end kicks merge with those of the neighboring step; $I=0$ for SC weights
equal to the cell counts of their segments, $(0,3,1,2,2,1,3,0)$ and $(0,2,3,1,1,3,2,0)$.

\begin{table*}[t]
\caption{First halves of T7, T7-1 and T9-2, and of the step-sign cells T7Ux3 and T7U+x3: rotation weights $a_k$ and
added turns $n_k$ for segments $k=0,1,\dots$, and kick weights $b_j$ for kicks $j=1,2,\dots$; the last kick listed is
the central one.}
\label{tab:coeffs}
\begin{ruledtabular}
\footnotesize
\begin{tabular}{lrrrrr}
 & 1st & 2nd & 3rd & 4th & 5th\\
\hline
\multicolumn{6}{l}{T7}\\
$a_k$ & $0.0486691284$ & $0.3425829747$ & $-0.8292550011$ & $0.9380028980$ & \\
$n_k$ & 0.5 & 0 & 0.5 & 0 & \\
$b_j$ & $0.2230318178$ & $0.1519598745$ & $-0.0063214327$ & $0.2626594807$ & \\
\hline
\multicolumn{6}{l}{T7-1}\\
$a_k$ & $0.1249973017$ & $-0.5110782542$ & $0.5817597754$ & $0.3043211771$ & \\
$n_k$ & 0 & 0.5 & 0 & 0 & \\
$b_j$ & $0.2499946034$ & $-0.0123914691$ & $0.1753531925$ & $0.1740873464$ & \\
\hline
\multicolumn{6}{l}{T9-2}\\
$a_k$ & $0.1834222177$ & $0.6956231135$ & $-0.9253328887$ & $0.3389220881$ & $0.2073654695$\\
$n_k$ & 0 & 0 & 0.5 & 0 & 0.5\\
$b_j$ & $0.1363809267$ & $-0.0113806982$ & $0.0739279299$ & $0.1760720079$ & $0.2499996675$\\
\hline
\multicolumn{6}{l}{T7Ux3 step ($h=-0.398$)}\\
$a_k$ & $0$ & $0.5491167358$ & $-2.2105263158$ & $2.1614095800$ & \\
$n_k$ & 0 & 0.5 & 0 & 0.5 & \\
$b_j$ & $0.2267001343$ & $0.2199078344$ & $-0.0033261796$ & $0.1134364217$ & \\
\hline
\multicolumn{6}{l}{T7U+x3 step ($h=+0.398$)}\\
$a_k$ & $0$ & $-1.8234843384$ & $-0.1765156616$ & $2.5000000000$ & \\
$n_k$ & 0 & 0.5 & 0.5 & 0 & \\
$b_j$ & $0.2316133588$ & $-0.0248026025$ & $0.0188259436$ & $0.5487266002$ & \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\section*{Code and data availability}
The code that builds the lattices and optics and runs the tests and the tracking, and the data behind the figures, are
available from the author on reasonable request.

\begin{acknowledgments}
This work was produced by FermiForward Discovery Group, LLC under Contract No.~89243024CSC000002 with the U.S.
Department of Energy, Office of Science, Office of High Energy Physics.

This manuscript, including the analysis, the numerical work and the text, was prepared by the AI model Claude Opus 5.5
(Anthropic) under the direction of J.~Eldred.
\end{acknowledgments}

\bibliography{refs_deep_sc}

\end{document}

%% file: figs/umer_v3/tab_da.tex
single octupole & twist & 5.85 / 7.54 / 6.30 & 6.08 / 6.97 / 6.30 & (0.67 / 6.08 / 5.85) & (1.35 / 3.49 / 5.85) \\
 & frozen & 5.85 / 7.54 / 6.30 & 6.08 / 6.86 / 6.08 & (0.00 / 0.00 / 5.18) & (0.90 / 1.80 / 4.95) \\
\addlinespace[2pt]
octupole channel & twist & 6.75 / 8.10 / 7.20 & 5.85 / 6.53 / 6.30 & (5.62 / 6.75 / 5.62) & (1.35 / 5.17 / 5.85) \\
 & frozen & 6.75 / 8.10 / 7.20 & 5.85 / 6.64 / 6.30 & (0.00 / 0.34 / 4.72) & (0.90 / 1.46 / 4.72) \\
\addlinespace[2pt]
T7Ux3 & twist & 6.53 / 7.76 / 7.20 & 6.08 / 8.10 / 7.88 & 6.53 / 8.89 / 7.65 & 6.53 / 8.21 / 7.42 \\
 & frozen & 6.53 / 7.76 / 7.20 & 5.85 / 8.32 / 7.42 & 6.30 / 8.32 / 7.20 & 6.75 / 7.99 / 7.20 \\
\addlinespace[2pt]
T7U+x3 & twist & 6.53 / 7.65 / 7.20 & 6.30 / 7.88 / 7.20 & (0.45 / 7.20 / 6.53) & (1.35 / 1.80 / 6.53) \\
 & frozen & 6.53 / 7.65 / 7.20 & 5.85 / 7.20 / 6.53 & (0.00 / 0.00 / 6.53) & (0.67 / 1.46 / 5.85) \\
\addlinespace[2pt]
r4a & twist & 6.08 / 6.41 / 6.08 & 5.85 / 6.53 / 5.85 & 5.85 / 6.53 / 6.08 & 5.85 / 6.53 / 6.08 \\
 & frozen & 6.08 / 6.41 / 6.08 & 5.85 / 6.41 / 5.85 & 6.08 / 6.41 / 6.08 & 6.08 / 6.30 / 6.08 \\
\addlinespace[2pt]
Y3+x3 & twist & 6.75 / 8.10 / 7.20 & 6.30 / 7.65 / 6.75 & (0.23 / 7.31 / 6.53) & (1.12 / 6.19 / 6.53) \\
 & frozen & 6.75 / 8.10 / 7.20 & 5.85 / 7.20 / 6.75 & (0.00 / 6.75 / 6.53) & (1.12 / 6.64 / 6.30) \\
\addlinespace[2pt]
Y3x3 & twist & 6.75 / 8.10 / 7.20 & 5.85 / 8.77 / 7.88 & 6.30 / 8.66 / 7.20 & 6.08 / 8.44 / 7.42 \\
 & frozen & 6.75 / 8.10 / 7.20 & 5.85 / 7.99 / 6.97 & 6.30 / 7.99 / 6.53 & 6.30 / 7.31 / 6.30 \\